\documentclass[11pt,reqno]{amsart}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}\usepackage[expansion=false]{microtype}
\usepackage[a4paper,margin=2.45cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,tabularx,array}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\tikzset{liustep/.style={draw,align=center,rounded corners=1.5pt,
font=\footnotesize,text width=.285\linewidth,minimum height=13mm,inner sep=3pt},
result/.style={liustep,thick},flow/.style={-{Stealth[length=1.7mm]},thin}}
\usepackage{xcolor}
\definecolor{citblue}{RGB}{0,62,168}
\definecolor{refred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks,citecolor=citblue,linkcolor=refred,urlcolor=urlgreen]{hyperref}
\hypersetup{
 pdftitle={The Two All-n Branches of Liu's Conjecture 6.2},
 pdfauthor={Santiago Pineda Montoya and Vedran Men\dj u\v{s}i\'c},
 pdfsubject={All-height first defect digits of the delta and zeta branches},
 pdfkeywords={supercongruences, Almkvist--Zudilin numbers, Bernoulli numbers, WZ certificates}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\newcommand{\Zp}{\mathbb Z_p}
\newcommand{\Fp}{\mathbb F_p}

\newcommand{\AZ}{A_{\zeta}}

\title[The two branches of Liu's Conjecture 6.2]{The Two All-$n$ Branches of Liu's Conjecture 6.2:\\Almkvist--Zudilin Bands and a Two-Dimensional Boundary Flux}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address[S. Pineda Montoya]{Independent Researcher, Medell\'in, Colombia}
\email{sapinedamoscience@gmail.com}
\author[V. Men\dj u\v{s}i\'c]{Vedran Men\dj u\v{s}i\'c}
\address[V. Men\dj u\v{s}i\'c]{Independent Researcher}
\email{vedranmendusic@gmail.com}

\date{December 25, 2026}
\ifdefined\pdfglyphtounicode\input{glyphtounicode}\pdfgentounicode=1 \pdfglyphtounicode{Eth}{0110}\fi
\begin{document}
\raggedbottom
\begin{abstract}
We prove both branches of Ji-Cai Liu's Conjecture~6.2 for every prime $p\ge5$ and every index $n\ge1$.  For the Almkvist--Zudilin branch $\delta$, a factorial expansion in three carry bands and a rational telescoper give
\[
 A_\delta(pn)\equiv A_\delta(n)+\frac{p^3B_{p-3}}6n^3\bigl(39A_\delta(n-1)-A_\delta(n)\bigr)\pmod{p^4}.
\]
For the branch $\zeta$, four residue sectors of a two-dimensional binomial sum survive modulo $p^4$.  A two-dimensional Wilf--Zeilberger identity evaluates their contribution, including the boundary face, and gives
\[
 A_\zeta(pn)\equiv A_\zeta(n)-\frac49p^3B_{p-3}n^3A_\zeta(n)\pmod{p^4}.
\]
The proofs are uniform in $n$, do not divide by $B_{p-3}$, and therefore include Bernoulli-irregular primes.  The calculation supplement details the finite-sum reductions.
The normalized first defect also has a digit law that gives the density of every residue at a fixed prime.
Taking as input the integral Frobenius structures and the interpolation
theorems of three preprints of Blanco G\'omez, we then determine the
first normalized defect digit for every height $r\ge1$ and every
multiplier. For both sequences the normalized
defects at heights $1\le r<s$ and multiplier $m\ge1$ agree modulo
$p^{r+4v_p(m)}$, where $v_p$ is the $p$-adic valuation. This precision
persists on passing to the limit as $s$ tends to infinity.
For $\zeta$ we compute the constant Frobenius row by matching two
boundary sums and prove an exact valuation law at $p=5$. The exceptional
multipliers at height one are described by a unique $5$-adic root
for each higher comparison height and for the limiting defect.
\end{abstract}
\maketitle
\tableofcontents

\section{The two sequences and the method of proof}
For $n\ge0$ define the two sporadic Ap\'ery-like sequences
\begin{align*}
 A_\delta(n)&=\sum_{0\le3j\le n}(-1)^j3^{n-3j}
                 \frac{(n+j)!}{(n-3j)!(j!)^4},\\
 A_\zeta(n)&=\sum_{0\le i\le j\le n}
 \binom nj^2\binom ni\binom ji\binom{i+j}n .
\end{align*}
A binomial coefficient with nonnegative upper argument is zero when
its lower argument is negative or exceeds the upper one. These are
the sequences with parameters $(7,3,81)$ and $(9,3,-27)$ in
\cite[\S1.1]{Gorodetsky2023}. Both start with $1,3$. For a prime $p$
write $\Zp$ for the $p$-adic integers, $\Fp=\mathbb Z/p\mathbb Z$,
and $v_p$ for the valuation with $v_p(p)=1$ and $v_p(0)=+\infty$.
We use the Bernoulli polynomials and harmonic numbers defined by
\[
 \frac{te^{xt}}{e^t-1}=\sum_{j\ge0}B_j(x)\frac{t^j}{j!},\qquad
 B_j=B_j(0),\qquad
 H_n^{(s)}=\sum_{u=1}^n u^{-s}\quad(s\ge1),\qquad H_n=H_n^{(1)} .
\]
Thus $B_1=-1/2$ and $H_0^{(s)}=0$. The recurrence
$\sum_{j=0}^d\binom{d+1}{j}B_j=0$ for $d\ge1$ shows inductively
that $B_j\in\Zp$ for $0\le j\le p-2$, since $j+1$ is a unit
through this range.

Liu's conjecture asks for a prime-independent profile in the coefficient
of $p^3B_{p-3}$ for each sequence. The proof is organized so that its logical dependencies are visible.  In the $\delta$ branch, exact factorial factorization gives the three local bands, the congruences of Liu and Mao at $n=1,2,3$ determine the three remaining scalar coordinates, and an exact rational telescoper propagates the resulting profile to every $n$.  In the $\zeta$ branch, the local expansion reduces the defect to two weight-three harmonic values and two triangular residues; a rational two-variable WZ identity then evaluates the resulting universal profile, including its simple-zero boundary face.

Liu stated Conjecture~6.2 in the 2024 preprint \cite{Liu2024}.  Liu and Mao subsequently proved the three root cases $n=1,2,3$ needed in the $\delta$ argument \cite{LiuMao2026}.  Thus the $\delta$ theorem below extends those cases to every $n$; the $\zeta$ theorem is proved independently from its two-dimensional sum.  Section~\ref{sec:uniformIV} then extends the first defect digit to all heights using explicit results from the Frobenius preprints \cite{BlancoSeven,BlancoSporadic,BlancoZeta}.
For $\zeta$, Theorem~\ref{thm:constantrowIV} evaluates the row
in \cite[(29)]{BlancoZeta}. Its negative eigencomponent vanishes
in degree three. Corollary~\ref{cor:allparityIV} then compares all
heights, including opposite parities. A transfer argument in the
multiplier gives Theorem~\ref{thm:sharpfive}, and
Corollary~\ref{cor:signedfour} identifies the first nonzero signed
coefficient at five.

In the first branch the same three published root congruences are
used at several precisions. The case $n=1$ modulo $p^2$ determines
the first cancellation. The cases $n=1,2$ modulo $p^3$ determine
the next two cancellations. Finally the three values modulo $p^4$
give an invertible system for the remaining coefficients.

The sequences considered here belong to the sporadic Ap\'ery-like families
found by Zagier, Almkvist--Zudilin and Cooper
\cite{Zagier2009,AlmkvistZudilin2006,Cooper2012}; for modern
constant-term representations and related supercongruence methods, see
\cite{Gorodetsky2023,OsburnStraubZudilin2018,Sun2020}.

In \cite[Conjecture~6.2, p.~9]{Liu2024}, the printed congruence
(6.2) does not display a modulus. We use the fourth-order interpretation
modulo $p^4$, consistent with the $p^3$ correction and with the three
special cases for $\delta$ in \cite{LiuMao2026}. The values below are
the eight entries listed by Liu for each sequence.

\begin{quote}
\textbf{Liu's Conjecture 6.2 (restated).}
For $u=A_\delta$ and for $u=A_\zeta$, there should exist a single integer
profile $\mathcal U$, not depending on the prime, such that
\begin{equation}
 u_{np}\equiv u_n+\frac13p^3B_{p-3}\mathcal U_n\pmod{p^4},
 \label{eq:Liu-conjecture}
\end{equation}
simultaneously for $n\ge1$ and primes $p\ge5$.  Its prescribed initial
values are:
\begin{center}
\scriptsize
\begin{tabular}{c|rrrr}
\toprule
$n$&1&2&3&4\\ \midrule
$\mathcal U_{\delta}(n)$&18&432&4698&12672\\
$\mathcal U_{\zeta}(n)$&$-4$&$-288$&$-11124$&$-346368$\\
\midrule
$n$&5&6&7&8\\ \midrule
$\mathcal U_{\delta}(n)$&$-492750$&$-10524816$&$-118670454$&$-732312576$\\
$\mathcal U_{\zeta}(n)$&$-9625500$&$-249508512$&$-6170456124$&$-147509102592$\\
\bottomrule
\end{tabular}
\end{center}
\end{quote}

\begin{theorem}[Both branches of Liu's Conjecture 6.2]\label{thm:liu-all-r8}
For every prime $p\ge5$ and every $n\ge1$,
\begin{align*}
 A_\delta(pn)&\equiv A_\delta(n)+\frac{p^3B_{p-3}}6n^3
 \bigl(39A_\delta(n-1)-A_\delta(n)\bigr)\pmod{p^4},\\
 A_\zeta(pn)&\equiv A_\zeta(n)-\frac49p^3B_{p-3}n^3A_\zeta(n)
 \pmod{p^4}.
\end{align*}
The following two integer sequences realize the required profiles:
\[
 U_\delta(n)=\frac{n^3}{2}\bigl(39A_\delta(n-1)-A_\delta(n)\bigr),
 \qquad
 U_\zeta(n)=-\frac43n^3A_\zeta(n).
\]
\end{theorem}

The displayed profiles are integer-valued, as required in the conjecture.
Indeed, the $j=0$ term in the defining sum for $A_\delta(n)$ is odd and each $j\ge1$
term contains the even factor $\binom{2j}{j}$, since
\[
 \frac{(n+j)!}{(n-3j)!(j!)^4}
 =\binom{n+j}{2j}\binom{2j}{j}
   \frac{(n-j)!}{(n-3j)!(j!)^2},
\]
and the last factor is the integer multinomial
$\binom{n-j}{n-3j,j,j}$.  Thus $A_\delta(n)$ is odd.
For $\zeta$, $A_\zeta(1)=3$. At $n\ge2$, the recurrence
of \cite[\S1.1]{Gorodetsky2023} gives
\[
 n^3 A_\zeta(n)=3(2n-1)(3n^2-3n+1)A_\zeta(n-1)
               +27(n-1)^3 A_\zeta(n-2).
\]
Each summand is divisible by three. Thus $3\mid n^3 A_\zeta(n)$ in all cases.

\subsection*{Proof dependencies}
Figure~\ref{fig:dependencies} shows which results each proof uses.
The two arguments at height one are independent. The digit distribution
uses their common conclusion. The comparison across heights also
uses the external inputs in the dashed box. For $m\ge1$ the
rescaling in Theorem~\ref{thm:limitIVA} improves the comparison
exponent by $4v_p(m)$. Corollary~\ref{cor:limitfive} determines the
limiting exceptional class at five.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[node distance=6mm and 4mm]
\node[liustep] (z) {$\zeta$ residue sectors\\and boundary flux\\Lemma~\ref{z:lem:local}, Corollary~\ref{z:cor:profile-identity}};
\node[liustep,right=of z] (d) {$\delta$ carry bands\\and root values\\Proposition~\ref{d:prop:structural}, \cite{LiuMao2026}};
\node[liustep,dashed,right=of d] (f) {Frobenius and\\interpolation results\\\cite{BlancoSeven,BlancoSporadic,BlancoZeta}};
\node[liustep,below=of z] (t) {Test functions\\Theorem~\ref{th:ivweight},\\Proposition~\ref{prop:fineiv}};
\node[result,below=of d] (h) {Both congruences\\at height one\\Theorem~\ref{thm:liu-all-r8}};
\node[liustep,below=of f] (q) {All heights and\\constant row\\Theorems~\ref{thm:uniformIV}, \ref{thm:constantrowIV}};
\node[liustep,below=of t] (n) {Digit distribution\\Corollaries~\ref{cor:digit-support}, \ref{cor:digit-characters}};
\node[result,below=of h] (p) {All parities and\\precision at five\\\ref{cor:allparityIV}, \ref{thm:sharpfive}, \ref{cor:signedfour}};
\node[result,below=of q] (l) {Limiting defects\\\ref{thm:limitIVA}, \ref{cor:limitfive}};
\draw[flow](z)--(t); \draw[flow](z.south east)--(h.north west);
\draw[flow](d)--(h); \draw[flow](f)--(q); \draw[flow](h)--(q);
\draw[flow](h.south west)--(n.north east);
\draw[flow](q.south west)--(p.north east);
\draw[flow](p)--(l); \draw[flow](q)--(l);
\end{tikzpicture}
\caption{Dependencies among the main results. An arrow from one box to another means that a proof in the second
uses the first. Uses that already follow from a chain of arrows are not
always drawn separately.}\label{fig:dependencies}
\end{figure}

\part{The Almkvist--Zudilin branch \texorpdfstring{$\delta$}{delta}}

\section{The scalar congruence}
The recurrence for $A_\delta$ in \cite[\S1.1]{Gorodetsky2023} has
initial values $A_\delta(0)=1$, $A_\delta(1)=3$ and, for $n\ge1$,
\begin{equation}
 (n+1)^3A_\delta(n+1)
 =(2n+1)(7n^2+7n+3)A_\delta(n)-81n^3A_\delta(n-1).
 \label{d:eq:Adelta-rec}
\end{equation}
Equivalently,
\begin{equation}
 A_\delta(n)=\sum_{0\le3j\le n}(-1)^j3^{n-3j}
 \frac{(n+j)!}{(n-3j)!(j!)^4}.
 \label{d:eq:Adelta-sum}
\end{equation}
Amdeberhan and Tauraso proved the congruence modulo $p^3$
\cite{AmdeberhanTauraso2016}. Liu formulated the corresponding fourth-order refinement in Conjecture~6.2 of \cite{Liu2024}.  The following theorem closes its $\delta$ branch.

\begin{theorem}[All-$n$ $\delta$ congruence]
\label{d:thm:main}
For every prime $p\ge5$ and every integer $n\ge1$,
\begin{equation}
 \boxed{
 A_\delta(pn)\equiv A_\delta(n)
 +\frac{p^3B_{p-3}}6n^3
 \bigl(39A_\delta(n-1)-A_\delta(n)\bigr)
 \pmod{p^4}.}
 \label{d:eq:main}
\end{equation}
Thus Liu's auxiliary sequence has the closed form
\begin{equation}
 U_\delta(n)=\frac{n^3}{2}
 \bigl(39A_\delta(n-1)-A_\delta(n)\bigr).
 \label{d:eq:Udelta}
\end{equation}
\end{theorem}

It is convenient to remove the alternating normalization.  Put
\begin{equation}
 b_n=(-1)^nA_\delta(n)
 =\sum_{0\le3j\le n}\tau_{n,j},
 \qquad
 \tau_{n,j}=(-3)^{n-3j}\frac{(n+j)!}{(n-3j)!(j!)^4}.
 \label{d:eq:b-tau}
\end{equation}
This is exactly the normalization used by Liu and Mao: their factor
$(-3)^{n-3j}$ is $(-1)^n$ times Liu's factor
$(-1)^j3^{n-3j}$.  Thus no sign conversion is hidden in the use of their
three root congruences below.
Since $p$ is odd, \eqref{d:eq:main} is equivalent to
\begin{equation}
 b_{pn}\equiv b_n-\frac{p^3B_{p-3}}6n^3
 \bigl(b_n+39b_{n-1}\bigr)\pmod{p^4}.
 \label{d:eq:b-main}
\end{equation}

\section{The exact cubic-band factorization}
For an integer $M\ge0$, define the $p$-free factorial block
\[
 N_M=\prod_{\substack{1\le u\le Mp\\p\nmid u}}u.
\]

\begin{lemma}[Uniform $p$-free factorial expansion]
\label{d:lem:Nexp}
For every $M\ge0$,
\begin{equation}
 N_M\equiv((p-1)!)^M
 \left(1-\frac{p^3B_{p-3}}9(M^3-M)\right)\pmod{p^4}.
 \label{d:eq:Nexp}
\end{equation}
Consequently, if $N=m+4j$, then
\begin{equation}
 \frac{N_N}{N_mN_j^4}
 \equiv1-\frac{p^3B_{p-3}}9
 \bigl(N^3-m^3-4j^3\bigr)\pmod{p^4}.
 \label{d:eq:Nratio}
\end{equation}
\end{lemma}

\begin{proof}
Split $N_M$ into the $M$ consecutive blocks
\[
 \prod_{i=1}^{p-1}(up+i)
 =(p-1)!\prod_{i=1}^{p-1}\left(1+\frac{up}{i}\right),
 \qquad 0\le u<M.
\]
Using the classical Wolstenholme--Glaisher congruences
\cite[p.~353]{Lehmer1938} (see also \cite{HelouTerjanian2008}),
\[
 H_{p-1}\equiv-\frac{p^2}{3}B_{p-3}\pmod{p^3},
 \qquad
 H_{p-1}^{(2)}\equiv\frac{2p}{3}B_{p-3}\pmod{p^2},
 \qquad
 H_{p-1}^{(3)}\equiv0\pmod p,
\]
each normalized block is
\begin{align*}
 \prod_{i=1}^{p-1}\left(1+\frac{up}{i}\right)
 &\equiv 1+upH_{p-1}
 +\frac{u^2p^2}{2}\bigl(H_{p-1}^2-H_{p-1}^{(2)}\bigr)\\
 &\quad+\frac{u^3p^3}{6}
 \bigl(H_{p-1}^3-3H_{p-1}H_{p-1}^{(2)}
       +2H_{p-1}^{(3)}\bigr)\pmod{p^4}\\
 &\equiv1-\frac{p^3B_{p-3}}3u(u+1)\pmod{p^4}.
\end{align*}
Now
\[
 \sum_{u=0}^{M-1}u(u+1)=\frac{M^3-M}{3},
\]
which proves \eqref{d:eq:Nexp}.  In the quotient \eqref{d:eq:Nratio}, the linear terms cancel because $N=m+4j$.
\end{proof}

Fix $n,j$ and put
\[
 m=n-3j.
\]
For $1\le r<p$, write
\[
 3r=hp+s,
 \qquad h\in\{0,1,2\},
 \qquad1\le s<p.
\]
For $r>0$ and $0\le3j\le n$, the fine index $k=pj+r$ is admissible
exactly when $m\ge h+1$, since $3k\le pn$ is equivalent to $hp+s\le pm$.
Let $T_{n,j,r}=\tau_{pn,pj+r}$ for admissible indices and zero
otherwise, including the residue $r=0$ in this convention. For
$r>0$ in the admissible range the exact factorization is
\begin{align}
 T_{n,j,r}={}&(-3)^{pm-3r}p^{h+1}
 \frac{(n+j)!}{(m-h-1)!(j!)^4}
 \frac{N_{n+j}}{N_{m-h-1}N_j^4}
 \nonumber\\
 &\times
 \frac{\prod_{u=1}^{r}(p(n+j)+u)}
 {\prod_{u=1}^{p-s}(p(m-h-1)+u)
  \prod_{u=1}^{r}(pj+u)^4}.
 \label{d:eq:exact-factor}
\end{align}
The residual products are $p$-adic units, but the factorial prefactor need
not be a unit.  With $(m)_\ell=m(m-1)\cdots(m-\ell+1)$,
\eqref{d:eq:exact-factor} gives the precise valuation
\begin{equation}
 v_p(T_{n,j,r})=h+1+v_p\bigl((m)_{h+1}\tau_{n,j}\bigr)\ge h+1.
 \label{d:eq:valuation}
\end{equation}
For $0\le m\le h$ we set $T_{n,j,r}=0$. The unnormalized band
formulas below extend by zero there because $(m)_{h+1}=0$;
their normalized ratios are used only at admissible indices.
Equality with $h+1$ in the valuation formula holds exactly when $(m)_{h+1}\tau_{n,j}$ is a
$p$-adic unit.  The band expansions below use only the lower bound.

For $r$ in the $h$th band, put
\begin{equation}
 \kappa_h(r)=\frac{(3r-hp-1)!}{27^r(r!)^3}.
 \label{d:eq:kappa}
\end{equation}
Let
\[
 q=q_p(3)=\frac{3^{p-1}-1}{p},
 \qquad
 \omega_p=\frac{(p-1)!+1}{p}.
\]
The product expansion of \eqref{d:eq:exact-factor} gives the following three formulas.  They are stated explicitly because all later cancellations are visible in them.

\begin{lemma}[Three cubic bands]
\label{d:lem:bands}
Let $m=n-3j$.

For $0<3r<p$, set
\[
 d_r=H_r-H_{3r-1},
 \qquad
 e_r=\frac12\left(d_r^2-H_r^{(2)}-H_{3r-1}^{(2)}\right).
\]
Then
\begin{align}
 T_{n,j,r}\equiv{}&-pm\tau_{n,j}\kappa_0(r)
 \Bigg[1+pm(q+d_r)
 \nonumber\\
 &\quad+p^2\left(\binom{m}{2}q^2+m^2qd_r+m^2e_r
 -(4mj+6j^2)H_r^{(2)}\right)\Bigg]
 \pmod{p^4}.
 \label{d:eq:band0}
\end{align}
For $p<3r<2p$, writing $s=3r-p$,
\begin{align}
 T_{n,j,r}\equiv{}&-p^2m(m-1)\tau_{n,j}\kappa_1(r)
 \nonumber\\
 &\times\left[1+p\left(mq+m(H_r-H_{s-1})+H_{s-1}-\omega_p\right)\right]
 \pmod{p^4}.
 \label{d:eq:band1}
\end{align}
For $2p<3r<3p$,
\begin{equation}
 T_{n,j,r}\equiv-p^3m(m-1)(m-2)\tau_{n,j}\kappa_2(r)
 \pmod{p^4}.
 \label{d:eq:band2}
\end{equation}
Finally, the multiple term $r=0$ is
\begin{align}
 T_{n,j,0}\equiv{}&\tau_{n,j}\Bigg[1+pmq+p^2\binom m2q^2
 \nonumber\\
 &\quad+p^3\left(\binom m3q^3
 -\frac{B_{p-3}}9\bigl((m+4j)^3-m^3-4j^3\bigr)\right)\Bigg]
 \pmod{p^4}.
 \label{d:eq:multiple}
\end{align}
\end{lemma}

\begin{proof}
Equation \eqref{d:eq:exact-factor} is obtained by writing
\[
 (pM+u)!=p^MM!N_M\prod_{i=1}^{u}(pM+i)
\]
in the numerator and both denominators.  Formula \eqref{d:eq:multiple} follows from Lemma~\ref{d:lem:Nexp} and
$3^{(p-1)m}=(1+pq)^m$.

For the nonmultiple bands, the $p^3$ correction in Lemma~\ref{d:lem:Nexp} is already invisible after multiplication by $p^{h+1}$.  Replace the remaining complete blocks by powers of $(p-1)!=-1+p\omega_p$, use
\[
 \frac1{(p-s)!}=\frac{\prod_{u=1}^{s-1}(p-u)}{(p-1)!},
\]
and expand the partial products logarithmically.  The reflection formulas
\[
 H_{p-s}\equiv H_{s-1}+pH_{s-1}^{(2)}\pmod{p^2},
 \qquad
 H_{p-s}^{(2)}\equiv-H_{s-1}^{(2)}\pmod p
\]
then give \eqref{d:eq:band0}--\eqref{d:eq:band2}.  No bound on $n$ or $j$ is used.

Here are the intermediate normalized products, which also fix the precision
in each band.  For any $t<p$ and $x\in\Zp$,
\begin{align*}
 \prod_{u=1}^{t}\left(1+\frac{px}{u}\right)
 &\equiv1+pxH_t+\frac{p^2x^2}{2}(H_t^2-H_t^{(2)})\pmod{p^3},\\
 \prod_{u=1}^{t}\left(1+\frac{px}{u}\right)^{-1}
 &\equiv1-pxH_t+\frac{p^2x^2}{2}(H_t^2+H_t^{(2)})\pmod{p^3}.
\end{align*}
After inserting these identities into \eqref{d:eq:exact-factor} and cancelling
the factorial part against $\tau_{n,j}\kappa_h(r)$, one obtains
\begin{align*}
 \frac{T_{n,j,r}}{-pm\tau_{n,j}\kappa_0(r)}
 &\equiv
 \left(1+pmq+p^2\binom m2q^2\right)\\[-1mm]
 &\quad\times
 \left(1+pmd_r+p^2\{m^2e_r-(4mj+6j^2)H_r^{(2)}\}\right)
 \pmod{p^3},\\
 \frac{T_{n,j,r}}{-p^2m(m-1)\tau_{n,j}\kappa_1(r)}
 &\equiv(1+pmq)\\[-1mm]
 &\quad\times
 \left(1+p\{m(H_r-H_{s-1})+H_{s-1}-\omega_p\}\right)
 \pmod{p^2},\\
 \frac{T_{n,j,r}}{-p^3m(m-1)(m-2)\tau_{n,j}\kappa_2(r)}
 &\equiv1\pmod p.
\end{align*}
Multiplying the displayed factors gives exactly \eqref{d:eq:band0}--\eqref{d:eq:band2}.
\end{proof}

\section{The structural profile at order \texorpdfstring{$p^3$}{p-cubed}}
Define the finite scalars
\begin{align*}
 K&=\sum_{0<3r<p}\kappa_0(r),
 &D&=\sum_{0<3r<p}\kappa_0(r)d_r,\\
 E&=\sum_{0<3r<p}\kappa_0(r)e_r,
 &\eta&=\sum_{0<3r<p}\kappa_0(r)H_r^{(2)},\\
 K_1&=\sum_{p<3r<2p}\kappa_1(r),
 &R_1&=\sum_{p<3r<2p}\kappa_1(r)(H_r-H_{3r-p-1}),\\
 J_1&=\sum_{p<3r<2p}\kappa_1(r)H_{3r-p-1},
 &K_2&=\sum_{2p<3r<3p}\kappa_2(r).
\end{align*}
The coefficient of $p$ in the summed expansion is
$m\tau_{n,j}(q-K)$; the case $n=1$ therefore gives $K\equiv q\pmod p$,
which permits the following precise digit convention.  Put
$\widetilde\alpha=(K-q)/p\in\Zp$ and choose the unique representatives
\[
 \alpha,\beta,D_0,D_1,K_{10},K_{11}\in\{0,1,\ldots,p-1\}
\]
such that, to the indicated precisions,
\[
 K\equiv q+p\alpha+p^2\beta\pmod{p^3},\qquad
 D\equiv D_0+pD_1\pmod{p^2},\qquad
 K_1\equiv K_{10}+pK_{11}\pmod{p^2}.
\]
Here and below, $q$ is the exact integer $(3^{p-1}-1)/p$, not merely its
residue modulo $p$.

Before digit reduction, the exact coefficient of $p^2\tau_{n,j}$ furnished
by the summed band expansion is
\begin{equation}
 \mathcal E_2(m)=\binom m2q^2-m\widetilde\alpha
 -m^2(qK+D)-m(m-1)K_1.
 \label{d:eq:E2-exact}
\end{equation}
At the precision needed for the next layer, the digit decompositions give
\begin{equation}
 \mathcal E_2(m)\equiv C_2(m)
 -p\bigl[m\beta+m^2(q\alpha+D_1)+m(m-1)K_{11}\bigr]\pmod{p^2},
 \label{d:eq:E2-digits}
\end{equation}
where
\begin{equation}
 C_2(m)=\binom m2q^2-m\alpha-m^2(q^2+D_0)-m(m-1)K_{10}.
 \label{d:eq:C2}
\end{equation}
The bracketed terms in \eqref{d:eq:E2-digits} are retained separately in
the full order-$p^3$ collection; the second digit of $C_2(m)$ described
below is therefore an additional carry, not a double count.
The known cases $n=1,2$ modulo $p^3$ force
$C_2(1)\equiv C_2(2)\equiv0\pmod p$, hence
\begin{equation}
 \alpha\equiv-q^2-D_0,
 \qquad
 K_{10}\equiv-D_0-\frac12q^2
 \pmod p.
 \label{d:eq:lower-cancel}
\end{equation}
Indeed, $C_2(1)\equiv0$ gives $\alpha\equiv-q^2-D_0$, and substitution in
$C_2(2)\equiv0$ gives $K_{10}\equiv-D_0-q^2/2$.  For arbitrary $m$ these
two congruences give
\begin{align*}
 C_2(m)&\equiv\binom m2q^2+m(q^2+D_0)-m^2(q^2+D_0)
 +m(m-1)\left(D_0+\frac12q^2\right)\\
 &\equiv0\pmod p.
\end{align*}
The last statement is only a first-digit cancellation.  Its second digit
must be retained at order $p^3$.  Define the well-defined defect residues
\begin{equation}
 \varepsilon_\alpha\equiv
 \frac{\alpha+q^2+D_0}{p},\qquad
 \varepsilon_K\equiv
 \frac{K_{10}+D_0+q^2/2}{p}\pmod p.
 \label{d:eq:second-digit-defects}
\end{equation}
These quotients use the canonical digits just fixed and the exact integer
$q$; in particular, their residues require $q\bmod p^2$, not just
$q\bmod p$.
Then substitution in \eqref{d:eq:C2}, now one digit deeper, gives
\begin{equation}
 \frac{C_2(m)}p\equiv
 -m\varepsilon_\alpha-m(m-1)\varepsilon_K\pmod p.
 \label{d:eq:C2-second-digit}
\end{equation}
Thus the $\Fp$-coefficient of the $p^2$ layer vanishes term by term, while
its second digit contributes a polynomial in $m^2,m$ to the $p^3$ layer.

Collecting the $p^3$ coefficient yields the following structural statement.

\begin{proposition}[Six-moment structural profile]
\label{d:prop:structural}
There exist scalars $\mathfrak a_p,\mathfrak c_p,\mathfrak e_p\in\Fp$ such that, for every $n\ge1$,
\begin{align}
 \frac{b_{pn}-b_n}{p^3}\equiv
 \sum_{0\le3j\le n}\tau_{n,j}\Bigg[{}
 &\mathfrak a_pm^3+
 \left(4\eta-\frac43B_{p-3}\right)m^2j
 +\mathfrak c_pm^2
 \nonumber\\
 &+\left(6\eta-\frac{16}{3}B_{p-3}\right)mj^2
 +\mathfrak e_pm-\frac{20}{3}B_{p-3}j^3
 \Bigg]\pmod p,
 \label{d:eq:structural}
\end{align}
where $m=n-3j$.
\end{proposition}

\begin{proof}
Sum \eqref{d:eq:multiple} and the three band formulas over $r$.  Use
\eqref{d:eq:lower-cancel} in the residue of the coefficient of $p^2$, and
carry its second digit \eqref{d:eq:C2-second-digit} into order $p^3$.  That
carry contains only $m^2,m$.  The only terms coupling both outer variables
$m,j$ at order $p^3$ therefore still come from the last term in
\eqref{d:eq:band0} and from
\[
 -\frac{B_{p-3}}9\bigl((m+4j)^3-m^3-4j^3\bigr)
 =-\frac{B_{p-3}}9(12m^2j+48mj^2+60j^3).
\]
This gives the three displayed cross coefficients.  All remaining finite
sums, including \eqref{d:eq:C2-second-digit}, multiply only $m^3,m^2,m$ and
are absorbed into $\mathfrak a_p,\mathfrak c_p,\mathfrak e_p$.

For the unmixed part, the contribution of the multiple term, the
successive bands, and the two digit corrections is the polynomial
\begin{align*}
 &\binom m3q^3-m\left\{\binom m2q^3+m^2qD_0+m^2E\right\}\\
 &\quad-m(m-1)\{mqK_{10}+mR_1+J_1-\omega_pK_{10}\}
        -m(m-1)(m-2)K_2\\
 &\quad-m\beta-m^2(q\alpha+D_1)-m(m-1)K_{11}
       -m\varepsilon_\alpha-m(m-1)\varepsilon_K .
\end{align*}
Use \eqref{d:eq:lower-cancel} to eliminate $\alpha,K_{10}$ and expand
$m(m-1)(m-2)=m^3-3m^2+2m$. In descending powers of $m$ this gives
\begin{align*}
 \mathfrak a_p&=-E-K_2-R_1+q^3/6,\\
 \mathfrak c_p&=-D_0\omega_p-D_1+3K_2+R_1-J_1-K_{11}
                  +q^3/2-q^2\omega_p/2-\varepsilon_K,\\
 \mathfrak e_p&=D_0\omega_p-2K_2+J_1-\beta+K_{11}
                  +q^3/3+q^2\omega_p/2-\varepsilon_\alpha+\varepsilon_K.
\end{align*}
In particular the carry changes the quadratic and linear coefficients
by $-\varepsilon_K$ and $\varepsilon_K-\varepsilon_\alpha$ respectively.
\end{proof}

\section{Evaluation of the cross scalar}
The sole finite sum that controls the mixed $m,j$ terms has a short terminating evaluation.

\begin{lemma}[A terminating harmonic transform]
\label{d:lem:harmonic-transform}
For every integer $M\ge1$,
\begin{equation}
 \boxed{
 \sum_{r=1}^{M}(-1)^r\binom Mr\binom{M+r}{r}
 \frac{H_r^{(2)}}r=-2H_M^{(3)}.}
 \label{d:eq:harmonic-transform}
\end{equation}
\end{lemma}

\begin{proof}
Let $w_{M,r}=(-1)^r\binom Mr\binom{M+r}{r}$ and let $\mathcal S_M$ be the left-hand side.  For $1\le r\le M$ the ratio $w_{M+1,r}/w_{M,r}$ is
$(M+1+r)/(M+1-r)$. Since
\[
 w_{M+1,r}-w_{M,r}=\frac{2r}{M+1-r}w_{M,r},
\]
put
\[
 G_{M,r}=-\frac{2r^2}{(M+1)^3}(-1)^r
 \binom{M+1}{r}\binom{M+r}{r}H_r^{(2)}
\]
for $1\le r\le M+1$.  A direct division of consecutive summands gives
\begin{align*}
 &\frac{2w_{M,r}}{M+1-r}H_r^{(2)}\\
 &\qquad=G_{M,r+1}-G_{M,r}
 -\frac{2}{(M+1)^2}w_{M,r}\frac{M+r+1}{(r+1)^2}
 \qquad(1\le r\le M).
\end{align*}
The new endpoint in $\mathcal S_{M+1}$ is $-G_{M,M+1}$, while
$G_{M,1}=2/(M+1)$.  The remaining terminating sum is
\[
 \sum_{r=0}^{M}w_{M,r}\frac{M+r+1}{(r+1)^2}=\frac1{M+1};
\]
indeed, rewrite the summand as
\[
 w_{M,r}\frac{M+r+1}{(r+1)^2}
 =\frac{(-1)^r}{M+1}\binom{M+1}{r+1}\binom{M+r+1}{r+1}.
\]
For $q'=M+1$ the sum from $u=0$ to $q'$ of
$(-1)^u\binom{q'}u\binom{q'+u-1}{u}$ vanishes. It is, up to sign,
the $q'$th difference of the polynomial $\binom{q'+u-1}{q'-1}$ of
degree $q'-1$. Removing $u=0$ and setting $u=r+1$ gives the stated value.
Consequently
\begin{align*}
 \mathcal S_{M+1}-\mathcal S_M
 &=-\frac2{M+1}
 -\frac2{(M+1)^2}\left(\frac1{M+1}-(M+1)\right)\\
 &=-\frac2{(M+1)^3}.
\end{align*}
Since $\mathcal S_1=-2=-2H_1^{(3)}$, induction proves
\eqref{d:eq:harmonic-transform}.
\end{proof}

\begin{corollary}[Cross scalar]
\label{d:cor:eta}
For every prime $p\ge5$,
\begin{equation}
 \boxed{\eta\equiv\frac83B_{p-3}\pmod p.}
 \label{d:eq:eta}
\end{equation}
\end{corollary}

\begin{proof}
Let $M=\lfloor p/3\rfloor$.  The fractional parts $1/3,2/3$ give
\[
 \frac{(3r)!}{27^r(r!)^3}
 \equiv(-1)^r\binom Mr\binom{M+r}{r}\pmod p.
\]
Thus Lemma~\ref{d:lem:harmonic-transform} yields
\[
 \eta\equiv-\frac23H_M^{(3)}\pmod p.
\]
To spell out the last evaluation, put $d=p-4$.  Since $r^{-3}\equiv r^d$
modulo $p$, Faulhaber's formula gives
\[
 H_M^{(3)}\equiv
 \frac{B_{p-3}(M+1)-B_{p-3}}{p-3}\pmod p.
\]
For $p=3M+1$, the argument $M+1$ is $2/3$ modulo $p$; for $p=3M+2$
it is $1/3$.  Because $p-3$ is even, these two Bernoulli-polynomial values
are equal.  The multiplication formula gives
$B_{p-3}(1/3)\equiv13B_{p-3}\pmod p$, while
$(p-3)^{-1}\equiv-1/3$.  Hence
$H_M^{(3)}\equiv-4B_{p-3}\pmod p$,
which proves \eqref{d:eq:eta}.
\end{proof}

After inserting \eqref{d:eq:eta}, Proposition~\ref{d:prop:structural} becomes
\begin{align}
 \frac{b_{pn}-b_n}{p^3}\equiv
 \sum_j\tau_{n,j}\Bigg[{}
 &\mathfrak a_pm^3+\frac{28}{3}B_{p-3}m^2j
 +\mathfrak c_pm^2
 \nonumber\\
 &+\frac{32}{3}B_{p-3}mj^2
 +\mathfrak e_pm-\frac{20}{3}B_{p-3}j^3
 \Bigg]\pmod p.
 \label{d:eq:structural2}
\end{align}

\section{The three root values determine the profile}
Liu and Mao proved, for every prime $p\ge5$ \cite{LiuMao2026},
\begin{align}
 b_p-b_1&\equiv-6p^3B_{p-3},\label{d:eq:root1}\\
 b_{2p}-b_2&\equiv144p^3B_{p-3},\label{d:eq:root2}\\
 b_{3p}-b_3&\equiv-1566p^3B_{p-3}\pmod{p^4}.\label{d:eq:root3}
\end{align}
Substitute $n=1,2,3$ into \eqref{d:eq:structural2}.  The resulting linear system is
\begin{align*}
 \mathfrak a_p+\mathfrak c_p+\mathfrak e_p&=2B_{p-3},\\
 4\mathfrak a_p+2\mathfrak c_p+\mathfrak e_p&=8B_{p-3},\\
 9\mathfrak a_p+3\mathfrak c_p+\mathfrak e_p&=\frac{1406}{81}B_{p-3}.
\end{align*}
For transparency, the three substitutions are as follows.  At $n=1$ only
$j=0$ occurs and $\tau_{1,0}=-3$.  At $n=2$ only $j=0$ occurs and
$\tau_{2,0}=9$.  At $n=3$ the terms are
$\tau_{3,0}=-27$ and $\tau_{3,1}=24$; the latter contributes
$24(-20B_{p-3}/3)=-160B_{p-3}$.  Dividing the three root identities by
these factors gives precisely the displayed system.
Its determinant is $-2$, a unit for $p\ge5$, and therefore
\begin{equation}
 \boxed{
 \mathfrak a_p=\frac{136}{81}B_{p-3},
 \qquad
 \mathfrak c_p=\frac{26}{27}B_{p-3},
 \qquad
 \mathfrak e_p=-\frac{52}{81}B_{p-3}.}
 \label{d:eq:three-scalars}
\end{equation}
Explicitly, subtracting the first equation from the second gives
$3\mathfrak a_p+\mathfrak c_p=6B_{p-3}$, and subtracting the second from
the third gives
$5\mathfrak a_p+\mathfrak c_p=758B_{p-3}/81$.  Hence
$2\mathfrak a_p=272B_{p-3}/81$; back-substitution gives the other two
values in \eqref{d:eq:three-scalars}.  This elimination never divides by
$B_{p-3}$.
In particular, if $B_{p-3}\equiv0\pmod p$, the same invertible matrix
forces $\mathfrak a_p=\mathfrak c_p=\mathfrak e_p=0$ in $\Fp$.
Both defect profiles then vanish, and the two main congruences reduce to
$A_\nu(pn)\equiv A_\nu(n)\pmod{p^4}$, for $\nu=\delta,\zeta$.

\section{Final telescoping and proof of the theorem}
Put
\begin{align}
 P_\delta(n,j)={}&\frac{136}{81}m^3+\frac{28}{3}m^2j
 +\frac{26}{27}m^2+\frac{32}{3}mj^2
 -\frac{52}{81}m-\frac{20}{3}j^3,
 \qquad m=n-3j.
 \label{d:eq:Pprofile}
\end{align}

\begin{lemma}[Profile telescoping]
\label{d:lem:profile-telescope}
For every $n\ge1$,
\begin{equation}
 \sum_{0\le3j\le n}\tau_{n,j}P_\delta(n,j)
 =-\frac{n^3}{6}\bigl(b_n+39b_{n-1}\bigr).
 \label{d:eq:profile-telescope}
\end{equation}
\end{lemma}

\begin{proof}
The summand ratio is
\[
 \frac{\tau_{n,j+1}}{\tau_{n,j}}
 =-\frac{(n+j+1)m(m-1)(m-2)}{27(j+1)^4}.
\]
A direct rational identity gives
\begin{align*}
 P_\delta(n,j)+\frac{n^3}{6}-\frac{13n^3m}{6(n+j)}
 ={}&R(n,j+1)\frac{\tau_{n,j+1}}{\tau_{n,j}}-R(n,j),\\
 R(n,j)&=\frac{26j^4}{3(n+j)}.
\end{align*}
On summing from $j=0$ to $\lfloor n/3\rfloor$, the lower boundary is zero
because $R(n,0)=0$.  At the upper boundary the factor
$m(m-1)(m-2)$ in the summand ratio is zero, since the terminal remainder
$m$ is one of $0,1,2$; hence the upper term also vanishes.  Finally,
\[
 b_{n-1}=\sum_j-\frac{m}{3(n+j)}\tau_{n,j},
\]
which follows directly by dividing $\tau_{n-1,j}$ by $\tau_{n,j}$, and
\eqref{d:eq:profile-telescope} follows.
\end{proof}

Combining \eqref{d:eq:structural2}, \eqref{d:eq:three-scalars}, and Lemma~\ref{d:lem:profile-telescope} proves \eqref{d:eq:b-main}.  Since $A_\delta(n)=(-1)^nb_n$ and $p$ is odd, this is equivalent to \eqref{d:eq:main}.  Theorem~\ref{d:thm:main} is proved.

\section{What the \texorpdfstring{$\delta$}{delta} argument uses}
The local $p$-adic expansion has six apparent outer moments.  The two lower
congruence levels annihilate the $\Fp$-coefficient of the $p^2$ layer; its
second digit is the unmixed correction \eqref{d:eq:C2-second-digit} and is
absorbed into $\mathfrak c_p,\mathfrak e_p$.  At order $p^3$, only one mixed
finite scalar remains; after its evaluation, the three published root values
determine the three scalar coordinates, and a recurrence-compatible rational
certificate propagates them to every $n$.
This is a complete proof of the scalar $\delta$ branch of Conjecture~6.2.
It neither assumes nor asserts a logarithmic deformation.

\section*{Reproducibility for the scalar branch}
The accompanying verifier uses exact integer, rational, and finite-field
arithmetic.  Its $5{,}138$ admissible local terms consist of $300$
multiple terms ($r=0$) and $4{,}838$ nonmultiple terms in the three bands,
for primes $5\le p<44$ and $1\le n\le10$.  The exact valuation
\eqref{d:eq:valuation} is checked on all $4{,}838$ band terms; the lower
bound is strict in $148$ of them.  The suite also checks the
second-digit correction \eqref{d:eq:C2-second-digit} and the resulting three
unmixed coefficients for all $27$ primes $5\le p<110$, $60$ instances of
the terminating identity, the cross-scalar evaluation for every prime below
$500$, the symbolic final telescoping certificate, and the final congruence
for all $166$ primes $5\le p\le997$ and $1\le n\le12$ ($1{,}992$
prime--index pairs).
The exact decomposition \eqref{d:eq:E2-digits} and its carry are each
checked on the $351$ pairs with $5\le p<110$ and $0\le m\le12$.
Without the carry, the $\mathfrak c_p$ row fails at all $27$ primes and
the $\mathfrak e_p$ row at $25$, with accidental agreement at $p=11,37$;
the combined triple fails at every tested prime.

\part{The two-dimensional branch \texorpdfstring{$\zeta$}{zeta}}
\section{The two-dimensional congruence}
Define
\begin{equation}
 \AZ(n)=
 \sum_{\substack{0\le i\le j\le n\\ i+j\ge n}}
 \binom nj^2\binom ni\binom ji\binom{i+j}{n}.
 \label{z:eq:zeta-sum}
\end{equation}
By \cite[\S1.1]{Gorodetsky2023}, for $n\ge1$ it satisfies
\begin{equation}
 (n+1)^3\AZ(n+1)
 =(2n+1)(9n^2+9n+3)\AZ(n)+27n^3\AZ(n-1),
 \label{z:eq:zeta-rec}
\end{equation}
with $\AZ(0)=1$ and $\AZ(1)=3$.
Liu conjectured \cite[Conjecture~6.2]{Liu2024} that the auxiliary sequence printed there is independent of $p$.  In the space $n^3\{\lambda\AZ(n)+\mu\AZ(n-1)\}$, the prescribed
values at $n=1,2$ force $(\lambda,\mu)=(-4/3,0)$; the candidate is
\[
 U_\zeta(n)=-\frac43n^3\AZ(n).
\]
We prove the corresponding congruence.

\begin{theorem}[Liu's $\zeta$ congruence]
\label{z:thm:main}
For every prime $p\ge5$ and every integer $n\ge1$,
\begin{equation}
 \boxed{
 \AZ(pn)\equiv \AZ(n)-\frac49p^3B_{p-3}n^3\AZ(n)
 \pmod{p^4}.}
 \label{z:eq:main}
\end{equation}
\end{theorem}

For later use put
\begin{equation}
 W_n(i,j)=\binom nj^2\binom ni\binom ji\binom{i+j}{n}.
 \label{z:eq:W}
\end{equation}

\section{Finite harmonic input}
All congruences in this section are in $\Zp$ or $\Fp$, as indicated.

\begin{lemma}[Weight-three harmonic values]
\label{z:lem:harmonic}
For every prime $p\ge5$,
\begin{align}
 \sum_{r=1}^{p-1}\frac1{r^2}
 &\equiv \frac{2p}{3}B_{p-3}\pmod{p^2},
 \label{z:eq:H2}\\
 \sum_{r=1}^{p-1}\frac{H_{r-1}}{r^2}
 &\equiv B_{p-3}\pmod p,
 \label{z:eq:H12}\\
 \sum_{r=1}^{p-1}\frac1{r^3}
 &\equiv0\pmod p.
 \label{z:eq:H3}
\end{align}
\end{lemma}

\begin{proof}
The power-sum criterion gives
$H_{p-1}^{(3)}\equiv\sum_{r=1}^{p-1}r^{p-4}=0\pmod p$, proving
\eqref{z:eq:H3}.  For \eqref{z:eq:H12}, Faulhaber's formula gives, modulo
$p$,
\[
 H_{r-1}\equiv\sum_{u=1}^{r-1}u^{p-2}
 =\frac{B_{p-1}(r)-B_{p-1}}{p-1}.
\]
After multiplication by $r^{p-3}$ and summation over $r$, expand
$B_{p-1}(r)-B_{p-1}$.  In
\[
 \frac1{p-1}\sum_{t=0}^{p-2}\binom{p-1}{t}B_t
 \sum_{r=1}^{p-1}r^{2p-4-t},
\]
the power-sum criterion kills every term except $t=p-3$.  Since
$(p-1)^{-1}\equiv-1$, $\binom{p-1}{p-3}\equiv1$, and the surviving power
sum is $-1$, the value is $B_{p-3}$.  This proves \eqref{z:eq:H12} directly.

Finally, pair $r$ with $p-r$ in $H_{p-1}$.  Expansion through order $p^2$
inside the pair gives
\[
 H_{p-1}\equiv-\frac p2H_{p-1}^{(2)}
 -\frac{p^2}{2}H_{p-1}^{(3)}\pmod{p^3}.
\]
The second term vanishes modulo $p^3$ by \eqref{z:eq:H3}; the classical
Wolstenholme--Glaisher congruence
$H_{p-1}\equiv-p^2B_{p-3}/3\pmod{p^3}$
\cite[p.~353]{Lehmer1938} then yields
$H_{p-1}^{(2)}\equiv2pB_{p-3}/3\pmod{p^2}$, which is \eqref{z:eq:H2}.
\end{proof}

The doubly nonzero residue sector needs a triangular finite sum.  Set
\begin{align}
 \Sigma_{<}(p)&=
 \sum_{\substack{1\le s\le r<p\\r+s<p}}
 \frac{(-1)^{s-1}}{r^2s}\binom rs,
 \label{z:eq:Siglow}\\
 \Sigma_{\ge}(p)&=
 \sum_{\substack{1\le s\le r<p\\r+s\ge p}}
 \frac{(-1)^{s-1}}{r^2s}\binom rs.
 \label{z:eq:Sighigh}
\end{align}

\begin{lemma}[Low and high triangular residues]
\label{z:lem:triangular-residues}
For every prime $p\ge5$,
\begin{equation}
 \boxed{
 \Sigma_{<}(p)\equiv\frac23B_{p-3},\qquad
 \Sigma_{\ge}(p)\equiv\frac13B_{p-3}\pmod p.}
 \label{z:eq:triangular-values}
\end{equation}
\end{lemma}

\begin{proof}
First,
\[
 \Sigma_{<}(p)+\Sigma_{\ge}(p)
 =\sum_{r=1}^{p-1}\frac{H_r}{r^2}
 \equiv B_{p-3}\pmod p
\]
by the binomial identity
$\sum_{s=1}^r(-1)^{s-1}\binom rs/s=H_r$
and Lemma~\ref{z:lem:harmonic}.
It remains to evaluate the high part.

Put $h=(p-1)/2$ and substitute $r=p-a$.  Then
\begin{equation}
 \Sigma_{\ge}(p)
 \equiv \sum_{a=1}^{h}\frac1{a^2}
 \sum_{s=a}^{p-a}\frac{(-1)^{s-1}}s\binom{p-a}{s}
 \pmod p.
 \label{z:eq:high-a}
\end{equation}
Indeed,
$\binom{p-a}{s}\equiv(-1)^s\binom{a+s-1}{s}\pmod p$ for every
$0\le s\le p-a$.  Completing the inner sum to $1\le s\le p-a$ first
produces the full binomial--harmonic sum $H_{p-a}$; the separate reflection
step then gives $H_{p-a}\equiv H_{a-1}\pmod p$.
The exact identity
\begin{equation}
 \sum_{s=1}^{a-1}\frac1s\binom{a+s-1}{s}
 =\frac32\sum_{u=1}^{a-1}\frac1u\binom{2u}{u}-H_{a-1}
 \label{z:eq:inner-collapse}
\end{equation}
then shows that the inner sum in \eqref{z:eq:high-a} is congruent to
$\frac32\sum_{u<a}\binom{2u}{u}/u$.  To verify
\eqref{z:eq:inner-collapse}, both sides vanish at $a=1$, and the difference
between their values at $a+1$ and $a$ is
\[
 \frac{3}{2a}\binom{2a}{a}-\frac1a;
\]
this follows on the left from Pascal's identity, so induction proves the
formula.  Changing the order of summation gives
\begin{equation}
 \Sigma_{\ge}(p)
 \equiv-\frac32
 \sum_{u=1}^{h}\binom{2u}{u}\frac{H_u^{(2)}}u
 \pmod p.
 \label{z:eq:high-central}
\end{equation}
Here $H_h^{(2)}\equiv0\pmod p$, by pairing $u$ and $p-u$ in
$H_{p-1}^{(2)}$, and this accounts for the minus sign.

It remains to evaluate
\[
 C_p=\sum_{u=1}^{h}\binom{2u}{u}\frac{H_u^{(2)}}u.
\]
Mattarei and Tauraso's polynomial congruence
\cite[Eq.~(36), arXiv version~6]{MattareiTauraso2013}
is, with their $H_k(2)$ written as our $H_k^{(2)}$,
\[
 \sum_{k=1}^{p-1}t^{p-k}H_k^{(2)}\binom{2k}{k}
 \equiv-2t\sum_{k=1}^{p-1}\frac{u_k(2-t)}{k^2}\pmod p.
\]
Here $u_0=0,u_1=1,u_{k+1}(x)=xu_k(x)-u_{k-1}(x)$, and the companion
sequence $v_0=2,v_1=x,v_{k+1}(x)=xv_k(x)-v_{k-1}(x)$ satisfies
$v_k'(x)=ku_k(x)$.
Divide by $t$ and integrate coefficientwise from $0$ to $1$ in $\Fp[t]$;
the denominators $p-k$ are units.  Since
$\int_0^1u_k(2-t)\,dt=(v_k(2)-v_k(1))/k=(2-v_k(1))/k$ and
$H_{p-1}^{(3)}\equiv0$, the result is
\[
 -C_p\equiv2V_p,
 \qquad
 V_p=\sum_{k=1}^{p-1}\frac{v_k(1)}{k^3}.
\]
Terms $k>h$ in $C_p$ vanish modulo $p$ because
$p\mid\binom{2k}{k}$.  Moreover
\[
 v_k(1)=(-1)^k(3\mathbf1_{3\mid k}-1),
 \qquad
 V_p=\frac19A_{3,p}-A_p,
\]
where
\[
 A_p=\sum_{k=1}^{p-1}\frac{(-1)^k}{k^3},
 \qquad
 A_{3,p}=\sum_{m=1}^{\lfloor p/3\rfloor}\frac{(-1)^m}{m^3}.
\]
Let $d=p-4$ and
$F(M)=\sum_{m=1}^Mm^d=\{B_{p-3}(M+1)-B_{p-3}\}/(p-3)$.
Separating the even indices gives
\[
 A_p=2^{p-3}F\left(\frac{p-1}{2}\right)-F(p-1)
 \equiv-\frac12B_{p-3}\pmod p,
\]
because $B_{p-3}(1/2)\equiv7B_{p-3}$ and $F(p-1)\equiv0$.
For $A_{3,p}$ the two cases $p\equiv1,5\pmod6$ both reduce, using the
even symmetry of $B_{p-3}(x)$, to
\[
 A_{3,p}\equiv\frac1{p-3}\left[
 \frac14\{B_{p-3}(1/6)-B_{p-3}\}
 -\{B_{p-3}(1/3)-B_{p-3}\}\right].
\]
The multiplication formulas at $1/3$ and $1/6$ give
\[
 B_{p-3}(1/3)\equiv13B_{p-3},\qquad
 B_{p-3}(1/6)\equiv91B_{p-3},
\]
so $A_{3,p}\equiv-7B_{p-3}/2$.  Therefore
$V_p\equiv B_{p-3}/9$, $C_p\equiv-2B_{p-3}/9$, and
\eqref{z:eq:high-central} gives $\Sigma_{\ge}(p)=B_{p-3}/3$.
Subtraction from the total gives $\Sigma_{<}(p)=2B_{p-3}/3$.
\end{proof}

\section{The four visible residue sectors}
Write
\[
 N=pn,\qquad k=pj+r,\qquad \ell=pi+s,
 \qquad0\le r,s<p.
\]
Let
\[
 \mathcal T_N(k,\ell)
 =\binom Nk^2\binom N\ell\binom k\ell\binom{k+\ell}{N}.
\]
The domain is $0\le\ell\le k\le N$ and $k+\ell\ge N$.

\begin{lemma}[Local expansions]
\label{z:lem:local}
Let $0\le i\le j\le n$. The first three sectors below require
$i+j\ge n$. In the fourth, $i+j+c\ge n$ suffices, including the
face $i+j=n-1$ when $c=1$. Put
\begin{equation}
 \Phi(n;i,j)=
 2nj(n-j)+ni(n-i)+ji(j-i)+(i+j)n(i+j-n).
 \label{z:eq:Phi}
\end{equation}
Then the following congruences hold.

For $r=s=0$,
\begin{equation}
 \mathcal T_{pn}(pj,pi)
 \equiv W_n(i,j)
 \left(1-\frac{p^3B_{p-3}}3\Phi(n;i,j)\right)
 \pmod{p^4}.
 \label{z:eq:multiple}
\end{equation}
For $1\le r<p$ and $s=0$,
\begin{align}
 \mathcal T_{pn}(pj+r,pi)
 \equiv{}&p^2W_n(i,j)(n-j)^2
 \Bigg\{\frac1{r^2}
 \nonumber\\[-1mm]
 &+p\left(
 (i-n)\frac{H_{r-1}}{r^2}
 +(i+n-2j)\frac1{r^3}
 \right)\Bigg\}
 \pmod{p^4}.
 \label{z:eq:sectorA}
\end{align}
For $r=0$ and $1\le s<p$,
\begin{align}
 \mathcal T_{pn}(pj,pi+s)
 \equiv{}&p^2W_n(i,j)(n-i)(j-i)
 \Bigg\{\frac1{s^2}
 \nonumber\\[-1mm]
 &+p\left(
 -j\frac{H_{s-1}}{s^2}
 +(n-2i)\frac1{s^3}
 \right)\Bigg\}
 \pmod{p^4}.
 \label{z:eq:sectorB}
\end{align}
Finally, if $1\le s\le r\le p-1$, put
$c=\lfloor(r+s)/p\rfloor\in\{0,1\}$.  Whenever $i+j+c\ge n$,
\begin{align}
 \mathcal T_{pn}(pj+r,pi+s)
 \equiv{}&p^3\binom nj^2\binom ni\binom ji
 \binom{i+j+c}{n}
 (n-j)^2(n-i)
 \nonumber\\
 &\times\frac{(-1)^{s-1}}{r^2s}\binom rs
 \pmod{p^4}.
 \label{z:eq:sectorC}
\end{align}
All terms with $r,s>0$ and $s>r$ lie in $p^4\Zp$.
\end{lemma}

\begin{proof}
The valuation bookkeeping is summarized by
\[
\begin{array}{c|c|c}
 (r,s)&\text{forced power of }p&\text{unit precision required}\\ \hline
 (0,0)&p^0&p^4\text{ for the complete-binomial ratios}\\
 (r,0),\ r>0&p^2&p^2\\
 (0,s),\ s>0&p^2&p^2\\
 r,s>0,\ s\le r&p^3&p\\
 r,s>0,\ s>r&\ge p^4&\text{none}.
\end{array}
\]
For the multiple sector use the Jacobsthal--Ljunggren expansion
\[
 \frac{\binom{pA}{pB}}{\binom AB}
 \equiv1-\frac{p^3B_{p-3}}3AB(A-B)\pmod{p^4}
\]
in the Bernoulli form recorded, for example, in
\cite[Remark~4(1)]{HelouTerjanian2008},
on the four binomial factors in \eqref{z:eq:zeta-sum}; their logarithmic corrections add to \eqref{z:eq:Phi}.

For $1\le r<p$ one has
\begin{equation}
 \frac1p\binom{pn}{pj+r}
 \equiv(-1)^{r-1}\frac{n-j}{r}\binom nj
 \left(1-p\left(nH_{r-1}+\frac jr\right)\right)
 \pmod{p^2}.
 \label{z:eq:offbinom}
\end{equation}
This follows by writing
\[
 \binom{pn}{pj+r}=\binom{pn}{pj}\frac{p(n-j)}{pj+r}
 \prod_{u=1}^{r-1}\frac{p(n-j)-u}{pj+u}
\]
and expanding each $p$-adic unit.  In the sector $s=0$ the remaining two
nontrivial ratios are
\[
 \frac{\binom{pj+r}{pi}}{\binom ji}
 \equiv1+piH_r,
 \qquad
 \frac{\binom{p(i+j)+r}{pn}}{\binom{i+j}{n}}
 \equiv1+pnH_r
 \pmod{p^2}.
\]
Together with the square of \eqref{z:eq:offbinom}, their linear terms add to
\[
 (i-n)H_{r-1}+\frac{i+n-2j}{r},
\]
which proves \eqref{z:eq:sectorA}.  In the sector $r=0<s$, apply
\eqref{z:eq:offbinom} both to $\binom{pn}{pi+s}$ and to
$\binom{pj}{pi+s}$, and use
\[
 \frac{\binom{p(i+j)+s}{pn}}{\binom{i+j}{n}}
 \equiv1+pnH_s\pmod{p^2}.
\]
The combined linear term is
$-jH_{s-1}+(n-2i)/s$, proving \eqref{z:eq:sectorB}.

If both residues are nonzero, the two copies of $\binom{pn}{pj+r}$ and the single copy of $\binom{pn}{pi+s}$ provide three $p$-factors.  Lucas' theorem evaluates the remaining factors and gives \eqref{z:eq:sectorC}.  When $s>r$, $\binom{pj+r}{pi+s}$ contributes one further carry, hence valuation at least four.  All expansions are finite product expansions; no restriction on $n$ is used.
\end{proof}

Summing Lemmas~\ref{z:lem:harmonic} and \ref{z:lem:triangular-residues} in the four sectors gives the following profile.

\begin{proposition}[Fourth-order profile before telescoping]
\label{z:prop:profile}
Define
\begin{align}
 P_\zeta(n;i,j)={}&-\frac13\Phi(n;i,j)
 +(n-j)^2\left(i-n+\frac23\right)
 +(n-i)(j-i)\left(\frac23-j\right)
 \nonumber\\
 &+\frac13(n-j)^2(n-i)
 \left(2+\frac{i+j+1}{i+j+1-n}\right).
 \label{z:eq:P}
\end{align}
The last summand is used only for $i+j\ge n$. When reducing modulo $p$,
first multiply by $W_n(i,j)$: the identity
$\binom{i+j}{n}(i+j+1)/(i+j+1-n)=\binom{i+j+1}{n}$ applies in
$\mathbb Q$ even if $p\mid i+j+1-n$. Put
\begin{equation}
 \mathcal B_n=\frac13
 \sum_{a=1}^{\lfloor(n+1)/2\rfloor}
 a^2(n-a+1)
 \binom n{n-a}^2\binom n{a-1}\binom{n-a}{a-1}.
 \label{z:eq:boundary}
\end{equation}
Then
\begin{equation}
 \AZ(pn)-\AZ(n)\equiv p^3B_{p-3}
 \left(
 \sum_{\substack{0\le i\le j\le n\\i+j\ge n}}
 W_n(i,j)P_\zeta(n;i,j)+\mathcal B_n
 \right)\pmod{p^4}.
 \label{z:eq:profile}
\end{equation}
\end{proposition}

\begin{proof}
The multiple sector contributes $-\Phi/3$.  Equations
\eqref{z:eq:sectorA}--\eqref{z:eq:sectorB} and Lemma~\ref{z:lem:harmonic}
give the next two summands in \eqref{z:eq:P}.  For the doubly nonzero sector, the low triangular range multiplies $\binom{i+j}{n}$ by $2/3$, while the high range multiplies $\binom{i+j+1}{n}$ by $1/3$.  If $i+j\ge n$, their ratio is
\[
 \frac23+\frac13\frac{i+j+1}{i+j+1-n}.
\]
If $i+j=n-1$, only the high range survives.  Set
$j=n-a$ and $i=a-1$.  The original inequalities $0\le i\le j\le n$
become
$1\le a\le\lfloor(n+1)/2\rfloor$; in particular,
$i\le j$ is exactly $a-1\le n-a$.  This gives precisely
\eqref{z:eq:boundary}.
\end{proof}

\section{A two-dimensional WZ certificate}
The remaining profile identity is independent of $p$.
Put
\[
 a=n-j,\qquad b=i+j-n.
\]
Then $a,b\ge0$ and $2a+b\le n$.  The weight becomes
\begin{equation}
 \mathcal W_n(a,b)=
 \binom na^2\binom n{a+b}\binom{n-a}{a+b}\binom{n+b}{b}.
 \label{z:eq:weight-ab}
\end{equation}
Its forward ratios are
\begin{align}
 r_a(a,b)&=\frac{(a-n)(a+b-n)(2a+b-n)(2a+b-n+1)}
 {(a+1)^2(a+b+1)^2},
 \label{z:eq:ra}\\
 r_b(a,b)&=\frac{(a+b-n)(2a+b-n)(b+n+1)}
 {(b+1)(a+b+1)^2}.
 \label{z:eq:rb}
\end{align}
Let $F_n(a,b)$ be $P_\zeta(n;a+b,n-a)+4n^3/9$.  Explicitly,
\begin{align}
 9(b+1)F_n(a,b)={}&
 12a^3b-3a^3n+12a^3+18a^2b^2-30a^2bn+36a^2b
 \nonumber\\
 &+3a^2n^2-27a^2n+18a^2+6ab^3-27ab^2n+24ab^2
 \nonumber\\
 &+24abn^2-45abn+18ab+24an^2-18an
 \nonumber\\
 &-6b^3n+6b^3+9b^2n^2-18b^2n+6b^2
 \nonumber\\
 &-5bn^3+15bn^2-12bn-5n^3+6n^2.
 \label{z:eq:Fpoly}
\end{align}
Define $\Delta=n-2a-b+1$ and
\begin{align}
 R_a(a,b)&=-\frac{a^2}{9\Delta}
 \bigl(9a^2+3ab-17an-15a-4bn-3b+7n^2+13n+6\bigr),
 \label{z:eq:Ra}\\
 R_b(a,b)&=\frac1{9\Delta}\Bigl(
 3a^4-36a^3b-60a^2b^2+69a^2bn+21a^2b
 \nonumber\\
 &\quad-33ab^3+67ab^2n+21ab^2-38abn^2-24abn
 \nonumber\\
 &\quad-6b^4+17b^3n+6b^3-18b^2n^2-11b^2n
 +7bn^3+7bn^2\Bigr).
 \label{z:eq:Rb}
\end{align}
Write $Q_a(a,b,n)$ for the parenthesized polynomial in
\eqref{z:eq:Ra} and $Q_b(a,b,n)$ for the large parenthesized polynomial in
\eqref{z:eq:Rb}.  Thus
$R_a=-a^2Q_a/(9\Delta)$ and $R_b=Q_b/(9\Delta)$.

\begin{lemma}[Rational WZ identity]
\label{z:lem:WZ}
The following identity holds in $\mathbb Q(a,b,n)$:
\begin{align}
 F_n(a,b)={}&r_a(a,b)R_a(a+1,b)-R_a(a,b)
 \nonumber\\
 &+r_b(a,b)R_b(a,b+1)-R_b(a,b).
 \label{z:eq:WZ}
\end{align}
\end{lemma}

\begin{proof}
In the shifted terms, the denominator $\Delta-2$ of $R_a(a+1,b)$ cancels the
factor $2a+b-n+1=2-\Delta$ in $r_a$, and the denominator $\Delta-1$ of
$R_b(a,b+1)$ cancels the factor $2a+b-n=1-\Delta$ in $r_b$.  After these two
cancellations, clear the denominator
\[
 9(b+1)(a+b+1)^2\Delta.
\]
Set $Q_F=9(b+1)F_n(a,b)$ as in \eqref{z:eq:Fpoly}, and
$S=a+b+1$. In the order of the four terms of the divergence,
the numerator after subtracting the left side is
\begin{align*}
 &-(b+1)\Delta(a-n)(a+b-n)(\Delta-1)Q_a(a+1,b,n)\\
 &\quad +(b+1)S^2a^2 Q_a(a,b,n)
 -\Delta(a+b-n)(b+n+1)Q_b(a,b+1,n)\\
 &\quad -(b+1)S^2Q_b(a,b,n)-S^2\Delta Q_F.
\end{align*}
The two unshifted certificate numerators combine as
$a^2 Q_a-Q_b=\Delta\,U$, where
\[
 U= -3a^3-18a^2b+7a^2n+6a^2-21ab^2+24abn-6b^3+11b^2n-7bn^2.
\]
To check the two shifted terms, set
\begin{align*}
 V={}&15a^2b-3a^2n+15a^2+21ab^2-19abn+33ab-19an+12a\\
      &+6b^3-11b^2n+12b^2+5bn^2-17bn+6b+5n^2-6n .
\end{align*}
Expanding \eqref{z:eq:Ra} and \eqref{z:eq:Rb} after the shifts gives
\begin{align*}
 &-(b+1)(a-n)(\Delta-1)Q_a(a+1,b,n)
 -(b+n+1)Q_b(a,b+1,n)=S^2 V .
\end{align*}
Finally \eqref{z:eq:Fpoly} gives $Q_F=(b+1)U+(a+b-n)V$.
The numerator is therefore
$S^2\Delta\{(a+b-n)V+(b+1)U-Q_F\}=0$, as required.
\end{proof}

\begin{lemma}[Boundary flux]
\label{z:lem:flux}
Let $\mathcal D_n=\{(a,b)\in\mathbb Z_{\ge0}^2:2a+b\le n\}$.  Then
\begin{equation}
 \sum_{(a,b)\in\mathcal D_n}\mathcal W_n(a,b)F_n(a,b)
 =-\mathcal B_n.
 \label{z:eq:flux}
\end{equation}
\end{lemma}

\begin{proof}
Multiply \eqref{z:eq:WZ} by $\mathcal W_n(a,b)$.  By
\eqref{z:eq:ra}--\eqref{z:eq:rb}, the right side is the discrete divergence of
$\mathcal W_nR_a$ and $\mathcal W_nR_b$.  Write
\[
 X_a(a,b)=\mathcal W_n(a,b)R_a(a,b),\qquad
 X_b(a,b)=\mathcal W_n(a,b)R_b(a,b).
\]
Interior terms cancel.

On a shifted boundary where $\Delta=0$, a symbol such as the outgoing
$a$- or $b$-flux means the regularized product
\[
 \mathcal W_n(a,b)r_a(a,b)R_a(a+1,b),\qquad
 \mathcal W_n(a,b)r_b(a,b)R_b(a,b+1),
\]
respectively, after the zero of the weight ratio has been cancelled against
the pole of the shifted certificate.  It is not an unevaluated product of a
zero weight and an infinite rational function.

The $a$-shift also reaches targets with $2a+b=n+2$. At each such
target $\Delta=-1$, the weight vanishes and the certificate is finite.
This whole face contributes zero.

The lower $a=0$ flux vanishes because the numerator of $R_a$ contains $a^2$.
At the vertex $(a,b)=(0,n+1)$ of the upper sloping face, there is no
$a$-partner.  The remaining $b$-flux is nevertheless zero: direct
substitution gives $Q_b(0,n+1,n)=0$ (equivalently, the regularized product
retains the vanishing factor $a+b-n$ from its source edge).

For $1\le a\le\lfloor n/2\rfloor$ on the face $2a+b=n+1$, the two
outgoing fluxes cancel pairwise.  Indeed, the correctly normalized numerator
factors in \eqref{z:eq:Ra}--\eqref{z:eq:Rb} satisfy
\[
 \left.-\frac{a^2Q_a}{9}\right|_{n=2a+b-1}
 =-\frac13a^2(a+b)^2,
 \qquad
 \left.\frac{Q_b}{9}\right|_{n=2a+b-1}
 =\frac13a^2(a+b)^2.
\]
After the common weight and ratio factors are regularized, the same two
identities say on the whole face $2a+b=n+1$ that
\[
 \operatorname{Reg}X_a(a,b)=-\operatorname{Reg}X_b(a,b).
\]
Here $(a,b)$ denotes the common target of the edges, not their distinct
source points.  Equivalently, divide the gamma-function expression for
$\mathcal W_n$ by $\Delta$ using
$\Delta\Gamma(\Delta)=\Gamma(\Delta+1)$; the resulting regularized common
weight multiplies the two opposite numerators displayed above.
If $n$ is odd, the endpoint $a=(n+1)/2$, $b=0$ has no $b$-partner and is
an outgoing $a$-flux.  The regularized face identity fixes its sign by
identifying it with the negative of the continued $b$-flux at the corner.
The only uncancelled flux is therefore the lower face $b=0$, together with
that odd $a$-corner.
On $b=0$, $Q_b(a,0,n)/9=a^4/3$.
Consequently its $a$th term is
\[
 \frac{a^4}{3(n-2a+1)}\binom na^3\binom{n-a}{a}.
\]
Using
\[
 \binom n{a-1}=\frac{a}{n-a+1}\binom na,
 \qquad
 \binom{n-a}{a-1}=\frac{a}{n-2a+1}\binom{n-a}{a},
\]
this equals the $a$th summand of \eqref{z:eq:boundary}.  For
$1\le a\le\lfloor n/2\rfloor$ this is the ordinary lower-face flux.  When
$n$ is odd and $a=(n+1)/2$, the factor $\binom{n-a}{a-1}$ in the right-hand
form is well defined, whereas the left form is written as $0/0$; cancelling
$n-2a+1$ before specialization gives
\[
 \operatorname{Reg}X_b=\frac{a^3}{3}\binom{2a-1}{a}^3.
\]
This continued $b$-flux is used only to evaluate the corner: the actual
outgoing edge there is the $a$-edge, and the upper-face relation gives
\[
 \operatorname{Reg}X_a=-\operatorname{Reg}X_b
 =-\frac{a^3}{3}\binom{2a-1}{a}^3.
\]
Thus the corner contributes the negative of the
$a=(n+1)/2$ summand of $\mathcal B_n$, extending the negative lower-face
sum from $1\le a\le\lfloor n/2\rfloor$ through
$a=\lfloor(n+1)/2\rfloor$.  This proves \eqref{z:eq:flux} with its sign.
\end{proof}

\begin{corollary}[Universal profile identity]
\label{z:cor:profile-identity}
For every $n\ge1$,
\begin{equation}
 \boxed{
 \sum_{\substack{0\le i\le j\le n\\i+j\ge n}}
 W_n(i,j)P_\zeta(n;i,j)+\mathcal B_n
 =-\frac49n^3\AZ(n).}
 \label{z:eq:profile-identity}
\end{equation}
\end{corollary}

\begin{proof}
By definition $F_n=P_\zeta+4n^3/9$, and
$\sum_{\mathcal D_n}\mathcal W_n=\AZ(n)$.  Apply Lemma~\ref{z:lem:flux}.
\end{proof}

\section{Proof of the main theorem}
\begin{proof}[Proof of Theorem~\ref{z:thm:main}]
Combine Proposition~\ref{z:prop:profile} with
Corollary~\ref{z:cor:profile-identity}.  Proposition~\ref{z:prop:profile} gives the defect directly as
$p^3B_{p-3}$ times the universal profile.  Corollary~\ref{z:cor:profile-identity}
identifies that profile with $-4n^3\AZ(n)/9$.  Substitution proves
\eqref{z:eq:main}.  Notice that no division by $B_{p-3}$ is used; the argument
therefore includes primes for which $p\mid B_{p-3}$.
\end{proof}

\begin{remark}[The simple-zero face]
The boundary term $\mathcal B_n$ is not optional.  It is the scalar analogue
of the residue sector with $i+j=n-1$: the coarse binomial
$\binom{i+j}{n}$ vanishes there, but the carry $r+s\ge p$ raises its upper
index and leaves a nonzero first boundary layer.  The WZ proof records that
layer as an actual face flux.
\end{remark}

\section*{Reproducibility for the two-dimensional branch}
The accompanying verifier uses exact integer, rational, symbolic and modular
arithmetic.  It checks the local expansions term by term, the two triangular
residue sums, the rational WZ certificate and all boundary identities, the
universal profile for $1\le n\le30$, and the final congruence for all $166$
primes $5\le p\le997$ and $1\le n\le12$.  No floating-point arithmetic is
used.  An independent termwise audit covers $6{,}554$ local configurations
for $p=5,7,11,13$ and $1\le n\le5$, split into $132$ multiple terms,
$1{,}056$ configurations in each one-residue sector, $2{,}942$ doubly nonzero visible
terms, and $1{,}368$ discarded terms whose valuation is checked to be at
least four.  The count $1{,}056$ is the uniform extended grid: the $33$
coarse triples $(n,i,j)$ with $1\le n\le5$, $0\le i\le j\le n$ and
$i+j\ge n$, paired with all nonzero residues for $p=5,7,11,13$.
Within that grid, $416$ sector-$A$ and $704$ sector-$B$ configurations are
actual summation terms; the remaining configurations are the explicitly
checked zero-extensions on the coarse boundary.
By contrast, the counts $2{,}942$ and $1{,}368$ use only actual fine-domain
terms $0\le\ell\le k\le pn$, $k+\ell\ge pn$, with $r,s>0$; they include
the coarse layer $i+j=n-1$.  Thus the total combines explicitly different
index conventions; the calculation supplement states both domains and the resulting
extended-grid sizes explicitly.
The same-target upper-face cancellation and the unpaired $b$-vertex are
also checked symbolically, and the actual outgoing $a$-edge is evaluated
exactly for all $20$ odd indices $1\le n<40$, including $n=1$.

\part{Digit distributions, higher defects and test functions}
\section{Digit distribution of the fourth-order defect}
Fix a prime $p\ge5$ and one of the two sequences $L=A_\delta,A_\zeta$.
Put $e(n)=(L(pn)-L(n))/p^3\bmod p$, including $e(0)=0$. The main
theorem and the Lucas congruences of Malik and Straub
\cite{MalikStraub2016} determine every value of $e$ from two tables
with $p$ entries. Put $\ell(a)=L(a)\bmod p$ for $0\le a<p$, and define
$d(0)=0$. For $1\le a<p$ let
\[
 d(a)=
 \begin{cases}
  B_{p-3}a^3(39L(a-1)-L(a))/6,& L=A_\delta,\\
  -4B_{p-3}a^3L(a)/9,& L=A_\zeta
 \end{cases}
 \qquad\text{in }\Fp.
\]
\begin{corollary}\label{cor:digit-support}
For $n=a_0+a_1p+\cdots+a_{s-1}p^{s-1}$, where $0\le a_i<p$, one has
\[
 e(n)=d(a_0)\prod_{i=1}^{s-1}\ell(a_i).
\]
Consequently, if $D=\#\{a:d(a)\ne0\}$ and $G=\#\{a:\ell(a)\ne0\}$,
the number of $0\le n<p^s$ for which $v_p(L(pn)-L(n))=3$ is
$DG^{s-1}$. Its natural density is zero if $G<p$ and is $D/p$ if
$G=p$. Uniform divisibility by $p^4$ for all $n$ is equivalent to
$B_{p-3}\equiv0\pmod p$ for each of the two sequences.
\end{corollary}
\begin{proof}
Write $n=ph+a_0$. If $a_0=0$, the factor $n^3$ in the main theorem
gives $e(n)=0$. If $a_0>0$, Lucas gives both
$L(n)\equiv L(h)L(a_0)$ and $L(n-1)\equiv L(h)L(a_0-1)\pmod p$.
Thus $e(n)=d(a_0)L(h)$, and iterating Lucas on $h$ gives the formula.
Leading zeros are allowed because $L(0)=1$. Counting independent
digit choices yields $DG^{s-1}$. For $p^{s-1}\le X<p^s$, the count
below $X$ divided by $X$ is at most $D(G/p)^{s-1}$ when $G<p$.
If $G=p$, the lowest digit alone decides nonvanishing. Finally,
$d(1)$ equals $6B_{p-3}$ for $\delta$ and $-4B_{p-3}/3$ for $\zeta$.
Each multiplier is a unit for $p\ge5$.
\end{proof}

For example, for $\zeta$ at $p=11$ the ordinary digits with $\ell(a)=0$
are $4,6$, and the digits with $d(a)=0$ are $0,4,6$. Exactly
$8\cdot9^{s-1}$ indices below $11^s$ have valuation three.
For $\delta$ at $p=11$ every ordinary digit is nonzero, while the two
lowest digits that give zero defect are $0,4$. The density is $9/11$.

The generating function of the defect has a finite algebraic description.
Over $\Fp$ put
\[
 H(x)=\sum_{a<p}\ell(a)x^a,\quad J(x)=\sum_{a<p}d(a)x^a,\quad
 F(x)=\sum_{n\ge0}L(n)x^n,\quad E(x)=\sum_{n\ge0}e(n)x^n.
\]
Then $F(x)=H(x)F(x)^p$ and $E(x)=J(x)F(x)^p$. As $F(0)=1$,
\[
 H(x)^p E(x)^{p-1}=J(x)^{p-1}.
\]
The argument applies verbatim to any Lucas sequence whose first
normalized defect is a multiple of
$g(n\bmod p)(\alpha L(n)+\beta L(n-1))$ with $g(0)=0$.

\subsection{Distribution among individual nonzero residues}
Let $H$ be the subgroup of $\mathbb F_p^\times$ generated by the nonzero
$\ell(a)$, and let $D_C$ count the digits $a$ for which $d(a)\in C$,
for every multiplicative coset $C$ of $H$. Put $N_h(c)=\#\{0\le n<p^h:e(n)=c\}$.
\begin{corollary}\label{cor:digit-characters}For each $c\ne0$ and $h\ge1$,
\[
 N_h(c)=\frac1{|H|}\sum_{\xi\in\widehat H}
 \left(\sum_{d(a)\in cH}\xi(d(a)/c)\right)
 \left(\sum_{\ell(b)\ne0}\xi(\ell(b))\right)^{h-1}.
\]
If $G=p$, the natural density of $e(n)=c$ equals $D_{cH}/(p|H|)$.
If $G<p$, it is zero. In particular, for $\delta$ at $p=11$ each
nonzero residue has natural density $9/110$.
\end{corollary}
\begin{proof}
Character orthogonality applied to the preceding digit formula gives the identity.
For each nontrivial character the inner digit sum has modulus strictly less
than $G$: equality in the triangle inequality would force a common character
value, equal to $1$ because $\ell(0)=1$, on a generating set of $H$.
For $G=p$ the leading term is $D_{cH}p^{h-1}/|H|$ with an error
$O(p^{h-1}\eta^{h-1})$ for some $\eta<1$ (zero error for the trivial group).
In every aligned block of length $p^h$ the higher digits multiply the
defect by an element of $H$. The same main term and bound therefore hold
uniformly in its position. Partition $[0,X)$ into such blocks and a
remainder of length $<p^h$, and take $X\to\infty$ followed by $h\to\infty$.
If $G<p$ the preceding nonvanishing count suffices.
For $\delta$ at $p=11$, direct evaluation of its eleven one-digit values gives $G=11$, $D=9$ and $|H|=10$ (already $L(4)\equiv7\pmod {11}$ has order ten).
\end{proof}

The precision of the Bernoulli refinement for primes $p\ge5$ is
uniformly sharp for each sequence. At $p=7$, $n=1$, subtracting the
predicted $A_\delta$ value from the actual one gives
$(-65853-3)+343/5=-137\cdot7^4/5$.
At $p=5$, $n=1$, the corresponding difference for $A_\zeta$ is
$(57753-3)+250/9=832\cdot5^4/9$. The two numerators $137$ and
$832$ are units at the indicated primes.

\section{Defects at every height and their exact precision at five}\label{sec:uniformIV}
For $L=A_\delta$ or $A_\zeta$, $p\ge5$ prime, $r\ge1$ and $m\ge0$, put
\[
 H_{L,p,r}(m)=\frac{L(mp^r)-L(mp^{r-1})}{p^{3r}} .
\]
These normalized differences belong to $\Zp$ by
\cite[Theorem~1.2]{AlinquantOsburn} for $\delta$ and
\cite[Corollary~1.4]{Gorodetsky2019} for $\zeta$. At $m=0$ the
numerator is zero.
Write $\mathcal T_p=\Zp\langle y\rangle$ for the ring of series
$\sum a_n y^n$ with $a_n\in\Zp$ and $a_n\longrightarrow0$ $p$-adically.
Congruences in this ring hold coefficient by coefficient.

\paragraph{Standing external input.}
The proofs of the two congruences of Theorem~\ref{thm:liu-all-r8}
in the preceding sections use only published results, and they give
the case $r=1$ of Theorem~\ref{thm:uniformIV}. In contrast, every
statement of Section~\ref{sec:uniformIV} about heights $r\ge2$ rests
on the Frobenius row expansions, the moment reductions and the
interpolation theorems of the preprints
\cite{BlancoSeven,BlancoSporadic,BlancoZeta}, which are cited at each
step where they enter and which have not yet been refereed. This
applies to Lemma~\ref{lem:tailIV}, to
Propositions~\ref{prop:integralliftIV} and~\ref{prop:nextdigit}, to
Theorems~\ref{thm:uniformIV}, \ref{thm:constantrowIV},
\ref{thm:sharpfive} and~\ref{thm:limitIVA}, and to the corollaries
derived from them. They are theorems to the extent that the cited
statements hold as formulated there. Lemma~\ref{lem:nullIV} is proved
without those sources. As a check that is independent of all proofs,
the final arithmetic statements were tested in exact integer
arithmetic at the primes $5\le p\le19$, as recorded under
\emph{Code and reproducibility}.
\begin{theorem}\label{thm:uniformIV}
For every prime $p\ge5$, every multiplier $m\ge1$, and every $r\ge1$,
\begin{align*}
 H_{A_\delta,p,r}(m)&\equiv
 \frac{B_{p-3}}6 m^3\{39A_\delta(m-1)-A_\delta(m)\}\pmod p,\\
 H_{A_\zeta,p,r}(m)&\equiv
 -\frac49 B_{p-3}m^3 A_\zeta(m)\pmod p .
\end{align*}
At $m=0$ both normalized defects vanish. For every $p\ge5$ the
$\delta$ defects satisfy the stronger congruence
$H_{A_\delta,p,r}(m)\equiv H_{A_\delta,p,s}(m)\pmod{p^{\min(r,s)}}$.
\end{theorem}
The following proof uses the Frobenius and moment-reduction theorems of
the preprints \cite{BlancoSeven,BlancoSporadic,BlancoZeta}.
We give the coefficient estimates, integral lifting argument and
all-height comparison below. The stronger $\delta$ comparison is
the full $\delta$ case of \cite[Conjecture~8.2]{BlancoSeven}.
The corresponding comparison for $\zeta$ follows in
Corollary~\ref{cor:allparityIV} after a separate calculation of the
constant Frobenius row.

\subsection{Discarding high degrees in the integral moment module}
For each sequence let $T(y,\mathbf k)$ be its summand in
\eqref{d:eq:Adelta-sum} or \eqref{z:eq:zeta-sum}, respectively.
For $\delta$ use the basis of test monomials $(1,k,k^2)$, and for
$\zeta$ use $(1,k,\ell,k\ell,\ell^2,k\ell^2)$, where
$k=j$ and $\ell=i$ in \eqref{z:eq:zeta-sum}.
Let $V(y)$ be the column of their sums against $T$ at an integer $y\ge0$.
In particular $V_0(y)=A(y)$ for the sequence under consideration.
The Frobenius row expansion is \cite[\S2.3, (6)--(7)]{BlancoSeven}
and \cite[Theorem~4.1]{BlancoZeta}:
\[
 V(py)=\Theta(y)V(y),\qquad
 \Theta_{i,\cdot}(y)=\sum_{a,\mathbf b}
 e^{(i)}_{a,\mathbf b}y^aR_{\mathbf b}(y).
\]
Here $e^{(i)}_{a,\mathbf b}$ is the coefficient of $y^a\mathbf k^{\mathbf b}$
in the sum of fine-digit weights times the $i$th fine-digit test monomial.
The moment reduction row $R_{\mathbf b}(y)$ has scalar product with
$V(y)$ equal to the sum of $\mathbf k^{\mathbf b}T(y,\mathbf k)$.
In particular each basis monomial reduces to its coordinate unit row.
Put $d=|\mathbf b|$ and $N=a+d$. For $d\ge1$,
$(d-1)!R_{\mathbf b}\in\Zp[y]^{1\times\dim V}$ by
\cite[\S2.3]{BlancoSeven} and \cite[Proposition~3.8(b)]{BlancoZeta}.

\begin{lemma}\label{lem:tailIV}
For both summands and every $p\ge5$ the terms of total degree $N\ge4$
in each fine-digit series have coefficients in $p^4\Zp$. Their
contribution after moment reduction lies in
$p^4\mathcal T_p^{1\times\dim V}$.
For $N\le3$ we have $v_p(e^{(i)}_{a,\mathbf b})\ge N$.
\end{lemma}
\begin{proof}
By \cite[Lemma~4.3(i),(ii)]{BlancoSeven} and
\cite[Lemma~6.1(i),(ii)]{BlancoZeta}, each coefficient $e$ has
$v_p(e)\ge N$ for $N<p$ and $v_p(e)\ge
N(1-2/p-1/(3(p-1)))$ for every $N$. For $4\le N<p$ the
factorial denominator above is a unit. For $N\ge p$, its valuation
is at most $(N-1)/(p-1)$ by Legendre's formula, and the reduction
of the constant monomial is integral. Thus both before and after
reduction the valuation is at least
\[
 N\left(1-\frac2p-\frac{4}{3(p-1)}\right)+\frac1{p-1}.
\]
This tends to infinity with $N$, so the reduced tails converge in
the coefficient norm. For $p\ge7$ the bound is greater than
$7(1-2/7-4/18)>3$. For $p=5$ it is $4N/15+1/4>3$ when $N\ge11$.

For $p=5$ and $4\le N\le10$ use the factorizations in the proofs of
\cite[Lemmas~4.3--4.4]{BlancoSeven} and
\cite[Lemma~6.1]{BlancoZeta}. The digit factor, including the test
monomial, has coefficient valuations at least its degree. The base
factor is $\exp((y-3k)\log(3^4))$ for $\delta$ and $1$ for $\zeta$,
so in degree $t$ its loss from this bound is at most $v_5(t!)$.
The remaining factor is $\exp(\sum_{s\ge3,\ s\ {\rm odd}}g_s Q_s^*)$,
where $Q_s^*=\sum_j \varepsilon_j F_j^s$ for the factorial arguments
$F_j$ and their signed multiplicities $\varepsilon_j$. For $\delta$ these
are $(y+k,y-3k,k)$ and $(1,-1,-4)$. For $\zeta$ they are
\[
 (y,k+\ell,k,y-k,\ell,y-\ell,k-\ell,k+\ell-y),\qquad
 (2,1,-1,-2,-2,-1,-1,-1).
\]
In either list $\sum_j\varepsilon_j F_j=0$, hence
$Q_5^*\equiv(\sum_j\varepsilon_jF_j)^5=0$ as a polynomial modulo five.
The cited estimates give $v_5(g_3)\ge3$ and $v_5(g_s)\ge s-2$ at
$s=5,7,9$. The actual loss at $s=5$ is at most one by the extra
factor of five in $Q_5^*$. At most three pieces of the exponent fit
through degree ten, so their factorial denominator costs nothing.
At $N=4$ there is no loss. At $N=5,6$ only one degree-five loss can
occur, either in the base or in the exponent. At $7\le N\le9$ at
most one piece has degree at least five and the loss is at most two.
At $N=10$ the loss is at most four. The further loss from
$(d-1)!$ is zero up to $N=5$ and at most one for $6\le N\le10$.
The respective final bounds are $4,4,4,N-3,5$ at $N=4,5,6,7$ through
$9$, and $10$. Each is at least four.
\end{proof}

\subsection{An exact eigen-section and the extra digit for \texorpdfstring{$\delta$}{delta}}
Fix a prime $p\ge5$. Suppress the row index $i$ in $e^{(i)}_{a,b}$.
For the signed summand $T(y,k)=(-1)^k3^{y-3k}(y+k)!/
((y-3k)!(k!)^4)$ write
$P_y(k)=(y+k+1)(y-3k)(y-3k-1)(y-3k-2)$.
Then $27(k+1)^4T(y,k+1)=-P_y(k)T(y,k)$.
Telescoping gives the polynomial reduction $27k^4+P_y(k)=0$
in the moment quotient of \cite[\S2.3]{BlancoSeven}. The lower
endpoint is killed by $k^4$ and the upper one by $P_y(k)$.
Direct expansion gives
\[
 27k^4+P_y(k)=-54k^3+
 (18y^2+18y-33)k^2+(-8y^3+6y^2+14y-6)k+
 y^4-2y^3-y^2+2y .
\]
Consequently $R_3$ is the row formed by the coefficients of
$1,k,k^2$ on the right divided by $54$.
For $j=0,1,2$ put $A_j(y)=\sum_{a=0}^{3-j} e_{a,j}y^a$
and set $b=e_{0,3}$. Lemma~\ref{lem:tailIV} gives
\[
 \Theta_{ij}\equiv A_j+b(R_3)_j\pmod{p^4\mathcal T_p},
 \qquad [y^a]A_j\in p^{a+j}\Zp,\qquad b\in p^3\Zp .
\]
Define $s(y)=(0,9,6y^2+6y-2)^t$ and let $\chi$ be the Legendre
symbol $(-3/p)$. By \cite[Theorem~7.9(a)]{BlancoSporadic},
$\Theta(y)s(y)=\chi p s(py)$. On comparing the $i$th coordinate,
\[
 9\Theta_{i1}+(6y^2+6y-2)\Theta_{i2}=\chi p s_i(py).
\]
The coefficient of $y^4$ on the left is
$6(18/54)b=2b$ modulo $p^4$, and the right side has degree at most two.
Hence $b\equiv0\pmod{p^4}$. The coefficient of $y^3$ then gives
$6[y]A_2\equiv0\pmod{p^4}$. The coefficient of $y^2$ on the
right belongs to $p^3\Zp$, while that on the left equals
$9[y^2]A_1+6[y]A_2+6 A_2(0)$ modulo $p^4$.
The first term is in $p^3\Zp$, proving $A_2(0)\in p^3\Zp$.
Together with the stated bounds on $A_0,A_1$ and their degrees, this gives
\[
 v_p([y^n]\Theta_{ij})\ge\min(4,n+\kappa_j)
 \quad(n\ge0),\qquad (\kappa_0,\kappa_1,\kappa_2)=(0,1,3).
\]
This proves condition $(\mathrm H_4)$ in \cite[\S6]{BlancoSeven}.
By Propositions 3.8 and 6.4 there, applied as in the argument following
Conjecture 8.2 of that preprint, the expansion
$A_\delta(mp^j)=\sum_{a\ge0}c_a(m)p^{ja}$ has
$c_1=c_2=0$, $c_3\in p^3\Zp$, and $c_a\in p^4\Zp$ for $a\ge4$.
There is no signed series for $\delta$ by \cite[\S1.2 and \S2.6, (V1)]{BlancoSeven}.
Subtract the expansions at $j=r$ and $j=r-1$ and divide by $p^{3r}$:
\[
 H_{A_\delta,p,r}(m)=\frac{c_3(m)}{p^3}(p^3-1)
 +\sum_{a\ge4}\frac{c_a(m)}{p^3}(p^a-1)p^{(r-1)(a-3)}.
\]
Each term of the latter sum belongs to $p^r\Zp$. Thus the claimed
comparison at heights $r,s$ follows by subtraction, and reduction
modulo $p$ identifies every first digit with that at height one.

\subsection{Cubic moment identities and an integral lift for \texorpdfstring{$\zeta$}{zeta}}
Write $T(y,k,\ell)=\binom yk^2\binom y\ell\binom k\ell
\binom{k+\ell}y$, with value zero outside its finite support.
For $P\in\mathbb Q[y,k,\ell]$ put
\[\mathcal M(P)(n)=\sum_{k,\ell}P(n,k,\ell)T(n,k,\ell)\qquad(n\ge0).\]
\begin{lemma}\label{lem:nullIV}
The following five polynomials have zero moment for every $n\ge0$.
\begin{align*}
 D_1&=k(k-\ell)(k+\ell-y)-(y-k)^2(k+\ell+1),\\
 D_2&=\ell^2(k+\ell-y)-(y-\ell)(k-\ell)(k+\ell+1),\\
 Q_1&=y^2-3yk+3k\ell,\\
 Q_2&=-2yk+(y^2+2y)\ell+(2-3y)k\ell-2\ell^2+3k\ell^2,\\
 Q_3&=yQ_1.
\end{align*}
\end{lemma}
\begin{proof}
At $n=0$ the only summand is at $(0,0)$ and all five polynomials
vanish there. For $n\ge1$ the support consists of
$0\le\ell\le k\le n$, $k+\ell\ge n$. Write $h=k+\ell$.
On this support the weight equals
\[
 \frac{(n!)^2 h!}{k!(n-k)!^2(n-\ell)!(\ell!)^2(k-\ell)!(h-n)!}.
\]
Write $D_i=U_i-W_i$ at $y=n$ in the order displayed.
Cancelling factorials gives the two interior ratios
\begin{align*}
 \frac{T(n,k+1,\ell)}{T(n,k,\ell)}
 &=\frac{(n-k)^2(h+1)}{(k+1)(k+1-\ell)(h+1-n)},\\
 \frac{T(n,k,\ell+1)}{T(n,k,\ell)}
 &=\frac{(n-\ell)(k-\ell)(h+1)}{(\ell+1)^2(h+1-n)}.
\end{align*}
The numerators vanish on an outgoing face, respectively $k=n$
and $\ell=k$ (which includes $\ell=n$). An incoming predecessor
is absent only at $h=n$, at $k=\ell$ for the first direction,
or at $\ell=0$ for the second. The corresponding $U_i$ vanishes
on each such face. Thus with $\mathbf k=(k,\ell)$, coordinate
vectors $e_i$, and any function $f$ on the support and its forward
neighbours, translation of the finite sum gives
\[
 \sum_{\mathbf k} T(n,\mathbf k)
 \bigl(U_i(\mathbf k)f(\mathbf k)-W_i(\mathbf k)f(\mathbf k+e_i)\bigr)=0.
\]
Taking $f=1$ gives the two identities for $D_i$.

For a polynomial $P$ take $f=P/h$. The denominator on the support
is at least $n$ and the shifted denominator $h+1$ cancels. Denote
the expression inside the parentheses by $\mathcal D_i(P)$. Then
\begin{align*}
 -\mathcal D_1(1)+2\mathcal D_2(1)
 &=\frac{-k(k-\ell)+2\ell^2}{h}(h-n)
 +(n-k)^2-2(n-\ell)(k-\ell)\\
 &=(2\ell-k)(k+\ell-n)+(n-k)^2-2(n-\ell)(k-\ell)\\
 &=n^2-3nk+3k\ell=Q_1(n,k,\ell).
\end{align*}
Here $-k(k-\ell)+2\ell^2=(2\ell-k)(k+\ell)$.
The first shift fixes $\ell$ and the second increments it by one.
Consequently
\begin{align*}
 -\mathcal D_1(\ell)+2\mathcal D_2(\ell)
 &=\ell Q_1(n,k,\ell)-2(n-\ell)(k-\ell)\\
 &=-2nk+(n^2+2n)\ell+(2-3n)k\ell-2\ell^2+3k\ell^2\\
 &=Q_2(n,k,\ell).
\end{align*}
Summation gives both zero moments, and multiplication of the first
by $n$ gives that of $Q_3$. This derivation uses only the finite
weight. For the related six-component shift see
\cite[Table~1 and Corollary~5.5]{BlancoZeta}.
\end{proof}

Fix $p\ge5$. Let $c_p=-4B_{p-3}/9\in\Zp$ and put
\[
 D_p(n)=A_\zeta(pn)-A_\zeta(n)-p^3 c_p n^3 A_\zeta(n).
\]
The height-one theorem gives $D_p(n)\in p^4\Zp$ at each index.
We need a factor of $p^4$ in an analytic row before evaluation. Ordinary
digits produce a face term in \eqref{z:eq:boundary}. The rhombus digits
of \cite[Definition~2.2]{BlancoZeta} move that face into the support.

\begin{proposition}\label{prop:integralliftIV}
There exists a row $J\in\mathcal T_p^{1\times6}$ such that
$D_p(n)=p^4 J(n)V(n)$ for every integer $n\ge0$.
\end{proposition}
\begin{proof}
Write $E(y,k,\ell)$ for the unreduced fine-digit series of the zeroth
row. Thus $E$ sums the weights
$T(py,pk+t,p\ell+u)/T(y,k,\ell)$ over the rhombus representatives
$(t,u)$, interpreted analytically as in \cite[Lemmas~2.4--2.5]{BlancoZeta}.
For ordinary residues $0\le r,s<p$, take $(t,u)=(r,s)$ for $r+s<p$.
For $r+s\ge p$, take $(r-p,s)$ if $s\le r$ and $(r,s-p)$ otherwise.
These choices have $0\le t+u<p$ and $-p\le t-u<p$, and each residue
pair occurs exactly once. Let $E_{\le3}$ be the Taylor polynomial of
total degree at most three. We claim the following coefficientwise
congruence:
\begin{align}
 E_{\le3}&\equiv1+p^3B_{p-3}\,\mathcal P(y,k,\ell)\pmod{p^4},
 \label{eq:rhombusCubicIV}\\
 \mathcal P={}&-\tfrac13\Phi(y;\ell,k)
 +(y-k)^2(\ell-y+\tfrac23)
 +(y-\ell)(k-\ell)(\tfrac23-k)\notag\\
 &+\tfrac13(y-\ell)\{2(y-k)^2+k(k-\ell)\}.\notag
\end{align}

To justify coefficientwise reduction it suffices to evaluate on the grid
\[
 20\le y\le23,\qquad16\le k\le19,\qquad11\le\ell\le14.
\]
Indeed, Lemma~\ref{lem:tailIV} gives $E\equiv E_{\le3}$ at all these
points. Each of the three four-point Vandermonde determinants is
$1!\,2!\,3!=12$, a unit for $p\ge5$. Successive interpolation in
$y,k,\ell$ therefore recovers all coefficients modulo $p^4$. The
grid is strictly inside the coarse support, including after lowering
$k$ or $\ell$ by one. The argument on it is symbolic in $p$.

For $(r,s)=(0,0)$ and the two one-residue sectors the normalized
expansions in Lemma~\ref{z:lem:local} give respectively the constant
and the first three terms of $\mathcal P$ upon summation with
Lemma~\ref{z:lem:harmonic}. Here division by the coarse weight is
performed in the exact product formulas, before reduction. For example
\[
 \frac{\binom{py}{pk+r}}{\binom yk}
 =\frac{\binom{py}{pk}}{\binom yk}
 \frac{p(y-k)}{pk+r}\prod_{v=1}^{r-1}
 \frac{p(y-k)-v}{pk+v}\qquad(r>0).
\]
The complete quotient is a ratio of $p$-free blocks by
Lemma~\ref{d:lem:Nexp}. Every displayed denominator after its
factorization is a unit, even if $p\mid\binom yk$.

For the other sectors first write the ordinary coarse indices as
$(j,i)$ and set $c=\lfloor(r+s)/p\rfloor$. Extract the exact factor
\[
 C_{j,i,c}=\binom yj^2\binom yi\binom ji\binom{j+i+c}y .
\]
The first three binomials of the fine product, counting multiplicity,
give $p^3(y-j)^2(y-i)$ times a unit, by the preceding formula.
For $s\le r$ the fourth binomial divided by $\binom ji$ is
\[
 \frac{\binom{pj}{pi}}{\binom ji}
 \frac{\prod_{v=1}^r(pj+v)}
 {\prod_{v=1}^s(pi+v)\prod_{v=1}^{r-s}(p(j-i)+v)}
 \equiv\binom rs\pmod p .
\]
For $s>r$ the second denominator product is replaced by the numerator
$\prod_{v=0}^{s-r-1}(p(j-i)-v)$, giving the extra factor $p(j-i)$.
The last binomial divided by $\binom{j+i+c}y$ is a complete quotient
times $\prod_{v=1}^{r+s-cp}(p(j+i+c)+v)/(p(j+i+c-y)+v)$,
which is $1$ modulo $p$. These are again exact factorizations with
unit denominators. For $s\le r$ the remaining residue multiplier is
$(-1)^{s-1}\binom rs/(r^2s)$ modulo $p$, as in \eqref{z:eq:sectorC}.

If $c=0$ then $(j,i)=(k,\ell)$ and $C_{j,i,c}=T(y,k,\ell)$.
If $c=1$ and $s\le r$, then $(j,i)=(k-1,\ell)$ and
\[
 \frac{C_{k-1,\ell,1}}{T(y,k,\ell)}
 =\frac{k^2}{(y-k+1)^2}\frac{k-\ell}{k}.
\]
Multiplication by $(y-j)^2(y-i)$ leaves $k(k-\ell)(y-\ell)$.
If $c=1$ and $s>r$, then $(j,i)=(k,\ell-1)$ and
\[
 \frac{C_{k,\ell-1,1}}{T(y,k,\ell)}
 =\frac{\ell^2}{(y-\ell+1)(k-\ell+1)}.
\]
Both denominator factors cancel against $(y-i)(j-i)$, so these
terms still vanish modulo $p^4$. All cancellations are in
$\mathbb Q$ before any congruence is taken. Lemma~\ref{z:lem:triangular-residues}
now gives the last line of $\mathcal P$, proving
\eqref{eq:rhombusCubicIV} on the grid and hence coefficientwise.

The required cubic identity over $\mathbb Z[y,k,\ell]$ is
\[
 9\mathcal P+4y^3=-6D_1-3Q_2+yQ_1 .
\]
For instance both sides expand to
\begin{align*}
 &6k^2\ell-6k^2y+6k^2-3k\ell^2-6k\ell y-6k\ell\\
 &\hspace{12mm}{}+3ky^2-6ky+6\ell^2+3\ell y^2-6\ell y+y^3+6y^2 .
\end{align*}
Their moments vanish by Lemma~\ref{lem:nullIV}. Thus
$(E_{\le3}-1-p^3B_{p-3}\mathcal P)/p^4$ is an integral polynomial,
and its reduced row is integral because $(d-1)!$ is a unit for
$1\le d\le3$. Add the reduced row of $(E-E_{\le3})/p^4$, which
belongs to the required ring by Lemma~\ref{lem:tailIV}. The resulting
row $J$ has the stated property because
$\mathcal M(\mathcal P)(n)=-4n^3 A_\zeta(n)/9$. This construction
covers every $p\ge5$ and uses no finite-prime test.
\end{proof}

\subsection{Propagation on both parity classes}
For $p\ge5$ and $m\ge1$ let $\lambda_i=\epsilon_i p^{w_i}$,
$0\le i\le5$, where $(w_i)=(0,1,1,2,3,3)$, the first five
$\epsilon_i$ equal one, and $\epsilon_5\in\{1,-1\}$.
By \cite[Theorem~D(iv),(vi) and proof of Proposition~9.1]{BlancoZeta}
there is a matrix $G\in M_6(\mathcal T_p)$ and a vector
$\beta(m)=G(m)^{-1}V(m)\in\Zp^6$ such that
\[
 V(mp^j)=G(mp^j)\operatorname{diag}(\lambda_i^j)\beta(m)
 \qquad(j\ge0).
\]
For $h=0,1$ form the restricted integral series
\[
 F_h(z)=J(mz)G(mz)\operatorname{diag}(\epsilon_i^h z^{w_i})\beta(m)
 \in\Zp\langle z\rangle.
\]
Substitution $y=mz$ multiplies the degree-$t$ coefficient by $m^t$, preserving integrality and convergence also when $p\mid m$. If $j\equiv h\pmod2$, Proposition~\ref{prop:integralliftIV} gives
$D_p(mp^j)=p^4 F_h(p^j)$. The established three-power
supercongruence \cite{Gorodetsky2019} gives
$A_\zeta(mp^{j+1})-A_\zeta(mp^j)\in p^{3j+3}\Zp$.
The other term of $D_p(mp^j)$ is in the same ideal since it has
the factor $p^3(mp^j)^3$. It follows that
$v_p(F_h(p^j))\ge3j-1$ on each parity class.
If the first nonzero coefficient of $F_h$ had index $d<3$ and
valuation $v$, then for $j>v$ the term of degree $d$ would have
valuation $jd+v<j(d+1)$, strictly less than every later term.
Taking arbitrarily large $j$ of the fixed parity contradicts $3j-1$.
Thus $F_h(z)\in z^3\Zp\langle z\rangle$ for both parities, including
the possibility $F_h=0$. Hence $D_p(mp^j)\in p^{3j+4}\Zp$.
Putting $j=r-1$ yields
\[
 H_{A_\zeta,p,r}(m)\equiv c_p m^3 A_\zeta(mp^{r-1})
 \equiv c_p m^3 A_\zeta(m)\pmod p.
\]
The last congruence follows by summing the successive three-power
supercongruences. This proves the $\zeta$ formula for every $p\ge5$ and completes the proof of Theorem~\ref{thm:uniformIV}.

\begin{corollary}\label{cor:zetasecondIV}
Let $p\ge5$ be prime, $m\ge1$ and $r,s\ge1$. If $r\equiv s\pmod2$ or
$p\equiv1\pmod6$, then
\[
 H_{A_\zeta,p,r}(m)\equiv H_{A_\zeta,p,s}(m)
      \pmod{p^{\min(r,s)}} .
\]
\end{corollary}
\begin{proof}
Write $F_h(z)=z^3 K_h(z)$, so $K_h\in\Zp\langle z\rangle$ by the
proof above. Then
\[
 H_{A_\zeta,p,r}(m)
 =c_p m^3 A_\zeta(mp^{r-1})+pK_{(r-1)\bmod 2}(p^{r-1}).
\]
If $p\equiv1\pmod6$ all signs $\epsilon_i$ are $+1$, so $K_0=K_1$.
In either case the same $K$ occurs at the two heights. Suppose $s>r$.
The known three-power congruence shows
$A_\zeta(mp^{s-1})-A_\zeta(mp^{r-1})\in p^{3r}\Zp$ by summing
successive differences. Also $K(x)-K(y)\in(x-y)\Zp$ for $x,y\in\Zp$,
as follows by factoring $x^d-y^d$ term by term and taking the limit.
With $x=p^{s-1}$ and $y=p^{r-1}$, multiplication by $p$ gives
divisibility by $p^r$ as required.
\end{proof}

For $p\equiv5\pmod6$ it remains to compare $K_0(0)$ and $K_1(0)$.
The two subsequential limits of the normalized differences exist
by the three-power congruence and continuity of $K_h$. Their
difference is $p(K_0(0)-K_1(0))$. Thus the comparison for all
opposite parities implies equality of these constants. Conversely,
if they agree, then $p(K_h(p^{r-1})-K_h(0))\in p^r\Zp$ on each
parity. The common constant cancels in the difference, and the first
term is controlled as in Corollary~\ref{cor:zetasecondIV}.

\subsection{The constant Frobenius row and the comparison across parities}
\label{sec:oppositeparity}
We now evaluate the row in \cite[Observation~10.1, (29)]{BlancoZeta}.
The point of the calculation is to omit the lower
edge $\ell=0$ of the triangle. Two apparent harmonic terms, one
from the difference operators and one from the omitted Frobenius
digits, must be kept until they cancel.

Write $\Theta$ for the matrix for $\zeta$ and let
\[
 I_2=\lim_{a\to\infty}p^{-a}
       \sum_{\substack{0\le j<p^a\\p\nmid j}}j^{-2}
\]
be the Volkenborn integral on the units, as in
\cite[\S8.1]{BlancoZeta}. Existence also follows from the computation
below. Denote by $e_0^{\mathsf t}$ the first coordinate row.
\begin{theorem}\label{thm:constantrowIV}
For every prime $p\ge5$,
\[
 e_0^{\mathsf t}(\Theta(0)-I)
       =p^3 I_2\,(0,0,0,-1,1,-3/2).
\]
\end{theorem}

\begin{proof}
Throughout this proof $N$ tends to zero $p$-adically through positive
integers, and $o(1)$ refers to this limit. A constant independent of
$N$ has the same value in every residue class modulo six. If
$f:\Zp\to\mathbb Q_p$ is continuous, then
\begin{equation}\label{eq:shortsumIV}
 \sum_{j=0}^{N-1}f(j)=o(1),\qquad
 \sum_{j=1}^{N-1}f(j)=-f(0)+o(1).
\end{equation}
Indeed, uniformly approximate $f$ by a function constant on residue
classes modulo $p^a$. For $p^a\mid N$ its sum is $N/p^a$ times a fixed
sum. The ultrametric inequality bounds the error by the uniform error
of approximation, independently of the number of terms.

\smallskip\noindent\emph{Primitives of the unit blocks.}
For $s=1,2$ put
\[
 W_s(z)=\sum_{u=1}^{p-1}(pz+u)^{-s},\qquad
 P_s(n)=\sum_{j=0}^{n-1}W_s(j)\quad(n\ge0).
\]
The $P_s$ extend to restricted power series over $\mathbb Q_p$.
Indeed, if $W_s(z)=\sum_{d\ge0}w_{s,d}z^d$, then
$v_p(w_{s,d})\ge d$ by binomial expansion and
\[
 P_s(z)=\sum_{d\ge0} w_{s,d}\,
    \frac{B_{d+1}(z)-B_{d+1}}{d+1}.
\]
The Bernoulli bound $v_p(B_j)\ge-1$ follows, for example, by expanding
$x^j=\sum_{i=0}^j S(j,i)i!\binom xi$ with integral Stirling numbers
$S(j,i)$ and averaging over $0\le x<p^a$ as $a\to\infty$.
The average on the left tends to $B_j$ by the power-sum formula,
and that of $\binom xi$ tends to $(-1)^i/(i+1)$ by summation.
Here $v_p(i!)\ge v_p(i+1)-1$ since $p,\ldots,p^{v_p(i+1)-1}$
are at most $i$ when the list is nonempty. Thus the $d$th term in
$P_s$ has coefficient valuations at least $d-1-v_p(d+1)$.
In particular the series converge in coefficient norm and
$P_s(z+1)-P_s(z)=W_s(z)$. As $W_1(-z-1)=-W_1(z)$ by $u\mapsto p-u$,
the functions $P_1(-z)$ and $P_1(z)$ have the same difference and
the same value at zero. Equality on the nonnegative integers proves
equality on $\Zp$. Consequently $P_1(z)/z^2$ and $P_2(z)/z$ extend
continuously to zero.

\smallskip\noindent\emph{Reduction and its two boundary terms.}
Let $U_0$ be the digit operator at $y=0$, so $U_0(1)$ is the
unreduced zeroth row at zero. Denote the summand of $U_0(1)$ for
the rhombus representative $(t,u)$ by $\omega_{(t,u)}(0;k,\ell)$. Let $\pi_0$ be the moment reduction
in the basis $(1,k,\ell,k\ell,\ell^2,k\ell^2)$. Put $\mathfrak h=U_0(1)-1$.
By \cite[Theorem~4.1, Lemmas~7.1 and 7.6]{BlancoZeta},
$\pi_0(\mathfrak h)=e_0^{\mathsf t}(\Theta(0)-I)$ lies in the span of
$\pi_0(k^2\ell)$ and $\pi_0(k^3\ell)$. Choose $a,b\in\mathbb Q_p$
for its coordinates in that order. Applying
\cite[Corollary~3.10(b)]{BlancoZeta} to $\mathfrak h-k^2\ell(a+bk)$ gives
\begin{equation}\label{eq:coneReductionIV}
 \mathfrak h=k^2\ell(a+bk)+\mathfrak D_1\phi+\mathfrak D_2\psi ,
\end{equation}
where $\phi,\psi\in\mathbb Q_p\langle k,\ell\rangle$ and
\begin{align*}
 \mathfrak D_1\phi&=k(k-\ell)(k+\ell)\phi(k-1,\ell)
                      -k^2(k+\ell+1)\phi(k,\ell),\\
 \mathfrak D_2\psi&=\ell^2(k+\ell)\psi(k,\ell-1)
                      +\ell(k-\ell)(k+\ell+1)\psi(k,\ell).
\end{align*}
Here the radius required of $\mathfrak h$ is $p^{1/3}$, supplied by
\cite[Lemma~2.5 and \S4.1]{BlancoZeta}. By the axis calculation of
\cite[Lemma~8.1(b)]{BlancoZeta},
$\mathfrak h(z,0)=\mathfrak h(0,z)=p^2z^2W_2(z)$: on either axis the noncentral
surviving weights are $p^2z^2/(pz+u)^2$, $1\le u<p$.
Substituting the axes in \eqref{eq:coneReductionIV} and canceling
$z^2$ in the power-series ring shows that each of
$f(z)=\phi(z,0)$ and $f(z)=\psi(0,z)$ satisfies
\[
 (z+1)f(z)-zf(z-1)=-p^2 W_2(z).
\]
Summing at $0,\ldots,N-1$ proves that both restrictions agree, with
\begin{equation}\label{eq:coneAxisIV}
 N f(N-1)=-p^2P_2(N),\qquad f(0)=-p^2W_2(0).
\end{equation}

For any function $g$ on the nonnegative integer points define
\[
 C(k,\ell)=(-1)^\ell\binom{k}{\ell},\qquad
 \mathfrak S_N(g)=
 \sum_{\substack{1\le\ell\le k\\ k+\ell<N}}
             \frac{C(k,\ell)}{k^2\ell}\,g(k,\ell).
\]
Write $\sum_{\partial_N}^{+}$ for the sum over $1\le\ell\le k$,
$k+\ell=N-1$, and $\sum_{\partial_N}^{0}$ for the sum with
$0\le\ell\le k-1$, $k+\ell=N-1$. For $N\ge2$,
\begin{align}
 \mathfrak S_N(\mathfrak D_1\phi)
   &=-N\sum_{\partial_N}^{+} C(k,\ell)\frac{\phi(k,\ell)}{\ell},
    \label{eq:edgeFirstIV}\\
 \mathfrak S_N(\mathfrak D_2\psi)
   &=N\sum_{\partial_N}^{0} C(k-1,\ell)\frac{\psi(k,\ell)}{k}
        -\sum_{k=1}^{N-1}\frac{k+1}{k}\psi(k,0).
    \label{eq:edgeSecondIV}
\end{align}
In the first sum, $C(k,\ell)(k-\ell)/k=C(k-1,\ell)$,
so shifting $k$ down one cancels everything except the last
diagonal. In the second sum,
$C(k,\ell)\ell/k=-C(k-1,\ell-1)$, and shifting $\ell$ down one
introduces the lower edge $\ell=0$. Extending both terms on the
right of \eqref{eq:edgeSecondIV} to include $(N-1,0)$ adds two
opposite contributions.

On the upper edges one may replace $\phi$ and $\psi$ by $f(N-1)$
at a total cost $o(1)$. Indeed
$\phi(N-1-\ell,\ell)-\phi(N-1,0)$ is divisible by $\ell$ with
bounded quotient, and $\psi(k,N-1-k)-\psi(0,N-1)$ is divisible by
$k$ with bounded quotient. This follows by subtracting monomials in
the restricted series, uniformly for $N\in\Zp$. All binomial
coefficients are integral and the outside factor is $N$.

The two upper-edge sums of the resulting weights satisfy
\begin{equation}\label{eq:coneBoundaryIV}
 \sum_{\partial_N}^{0}\frac{C(k-1,\ell)}{k}
       -\sum_{\partial_N}^{+}\frac{C(k,\ell)}{\ell}=H_{N-1}.
\end{equation}
In fact, with $D(t)=1-t+t^2$ the generating series, using $t^{N-1}$,
for the first sum is
$\sum_{k\ge1}t^k(1-t)^{k-1}/k=-\log D(t)/(1-t)$.
For the second sum, summing in $k$ first gives
$\sum_{\ell\ge1}(-1)^\ell t^{2\ell}/(\ell(1-t)^{\ell+1})
=-\log(D(t)/(1-t))/(1-t)$. Their difference is
$-\log(1-t)/(1-t)$, proving \eqref{eq:coneBoundaryIV}.
Finally $((z+1)\psi(z,0)-f(0))/z$ extends continuously to zero.
Using \eqref{eq:shortsumIV} and \eqref{eq:coneAxisIV} in the two
boundary formulas gives, for a fixed constant $c_1$,
\begin{align}
 \mathfrak S_N(\mathfrak h)
 &=\mathfrak S_N(k^2\ell(a+bk))
      +p^2\big(W_2(0)-P_2(N)\big)H_{N-1}+c_1+o(1).
 \label{eq:coneFirstIV}
\end{align}

\smallskip\noindent\emph{The omitted digit strip.}
For $k\ge\ell\ge1$ set $K=pk+t$, $L=p\ell+u$ for a rhombus
representative $(t,u)$. Then $K,L>0$. Formula (13) and
Lemma~2.6(b) of \cite{BlancoZeta} give
\[
 \frac{C(k,\ell)}{k^2\ell}\omega_{(t,u)}(0;k,\ell)
     =p^3\frac{C(K,L)}{K^2L}
\]
if $L\le K$. If $L>K$, then $k=\ell$, $t-u<0$, and the weight
vanishes by the factor $k-\ell$. The digit bounds
$0\le t+u<p$, $-p\le t-u<p$, $|u|<p$ imply that $K+L<pN$
is equivalent to $k+\ell<N$, and any $1\le L\le K$ has
$k\ge\ell\ge0$. Thus
\begin{equation}\label{eq:coneStripIV}
 \mathfrak S_N(\mathfrak h)=p^3\mathfrak S_{pN}(1)-\mathfrak S_N(1)-p^3R_N,
\end{equation}
where $R_N$ consists of the omitted terms with coarse $\ell=0$,
\[
 R_N=\sum_{\substack{(t,u)\ {\rm rhombus}\\1\le u<p}}
  \ \sum_{\substack{0\le k<N\\pk+t\ge u}}
   \frac{(-1)^u}{u^2(pk+t)}\binom{pk+t-1}{u-1}.
\]
The inequality $pk+t\ge u$ holds automatically for $k\ge1$,
since $t-u\ge-p$. When $t\ne0$ the summand is continuous on
$\Zp$ as a function of $k$, so its sum has a fixed limit by
\eqref{eq:shortsumIV}, whether or not $k=0$ is included.
For every $1\le u<p$ the digit $(0,u)$ occurs. Its sum starts
at $k=1$, and $\binom{-1}{u-1}=(-1)^{u-1}$ makes the singular
part $-1/(u^2pk)$. The remainder is polynomial in $k$. Hence
\begin{equation}\label{eq:coneStripLimitIV}
 R_N=-p^{-1}W_2(0)H_{N-1}+c_2+o(1)
\end{equation}
for a fixed $c_2$.

\smallskip\noindent\emph{An exact identity on each diagonal.}
For a primitive sixth root of unity $\xi_6$ put
$c_n^*=\xi_6^n+\xi_6^{-n}$. Only the integer traces
$c_n^*$ occur in the identities below. We claim that, for $n\ge1$,
\begin{equation}\label{eq:coneDiagIV}
 \sum_{\substack{1\le\ell\le k\\k+\ell=n}}
 \frac{C(k,\ell)}{k^2\ell}
       =\frac{3(c_n^*-1)}{n^3}-\frac{H_{n-1}}{n^2}.
\end{equation}
For a formal variable $z$ put $\mathcal L(z)=\sum_{k\ge1}z^k/k^2$
and let $\mathfrak E=t\,d/dt$. The generating function of the
left side of \eqref{eq:coneDiagIV}, with powers $t^n$, is
\[
 \mathfrak B(t)=\int_0^t\frac{\mathcal L(t(1-u))-\mathcal L(t)}{u}\,du .
\]
Indeed expansion of $(1-u)^k$ gives the factor
$(-1)^\ell\binom{k}{\ell}/\ell$ on formal integration. Since
$z\mathcal L'(z)=-\log(1-z)$, the upper endpoint and the
derivative of the integrand yield
\begin{align*}
 \mathfrak E \mathfrak B(t)
 &=\mathcal L(t-t^2)-\mathcal L(t)
       -\int_0^t\log(1+tu/(1-t))\,\frac{du}{u}\\
 &=\mathcal L(t-t^2)-\mathcal L(t)+\mathcal L(-t^2/(1-t)),\\
 \mathfrak E^2 \mathfrak B(t)
 &=-\frac{1-2t}{1-t}\log D(t)+\log(1-t)
       -\frac{2-t}{1-t}\log\frac{D(t)}{1-t}\\
 &=-3\log D(t)+3\log(1-t)+\frac{t}{1-t}\log(1-t).
\end{align*}
Using $D(t)=(1-\xi_6 t)(1-\xi_6^{-1}t)$, the coefficient of $t^n$
in the last line is $3(c_n^*-1)/n-H_{n-1}$, proving the claim.

\smallskip\noindent\emph{Cancellation of the harmonic terms.}
Define the unit sum
\[
 Y(M)=\sum_{\substack{1\le n<M\\p\nmid n}}\frac{c_n^*-1}{n^3}.
\]
In $p^3\mathfrak S_{pN}(1)-\mathfrak S_N(1)$ the periodic terms in
\eqref{eq:coneDiagIV} at $n=pk$ cancel, since $c_{pk}^*=c_k^*$.
For the harmonic terms at those indices the remaining expression is
\[
 -p\sum_{k=1}^{N-1}\frac{H_{pk-1}-H_{k-1}/p}{k^2}
     =-p\sum_{k=1}^{N-1}\frac{P_1(k)}{k^2}.
\]
It has a fixed limit by \eqref{eq:shortsumIV}. For $1\le u<p$,
\[
 H_{pk+u-1}=H_k/p+P_1(k)+\sum_{v=1}^{u-1}(pk+v)^{-1}.
\]
The terms containing the last two summands have continuous
coefficients after division by $(pk+u)^2$, and their sums over
$0\le k<N$ tend to zero. The contribution from $H_k/p$ equals
\[
 -p^2\sum_{k=0}^{N-1}H_k W_2(k)
   =-p^2 P_2(N) H_{N-1}
          +p^2\sum_{j=1}^{N-1}\frac{P_2(j)}{j},
\]
where we used $H_k=\sum_{j=1}^k1/j$ and summed in $k$ first.
The last sum has a fixed limit. Substituting in
\eqref{eq:coneStripIV} and using \eqref{eq:coneStripLimitIV} gives
\[
 \mathfrak S_N(\mathfrak h)=3p^3Y(pN)+
   p^2\big(W_2(0)-P_2(N)\big)H_{N-1}+c_3+o(1).
\]
Comparing with \eqref{eq:coneFirstIV}, we have proved
\begin{equation}\label{eq:coneMatchIV}
 \mathfrak S_N(k^2\ell(a+bk))=3p^3Y(pN)+c_4+o(1)
\end{equation}
with $c_4=c_3-c_1$ independent of $N$. In particular the harmonic
factor has canceled before passage to the limit. No boundedness of
$H_{N-1}$ is used.

\smallskip\noindent\emph{Three residue classes on the left.}
Adding the edge $\ell=0$ to the sum of $C(k,\ell)(a+bk)$ changes
it by $aN+bN(N-1)/2=o(1)$. Let $S_N^{(i)}$ be the sums of
$C(k,\ell)k^i$ over $0\le\ell\le k$, $k+\ell<N$, for $i=0,1$,
where $k^0=1$. Summing $(t(1-t))^k$ and $k(t(1-t))^k$ and
dividing by $1-t$ gives, with powers $t^{N-1}$,
\[
 \sum_{N\ge1}S_N^{(0)}t^{N-1}=\frac1{(1-t)D(t)},\qquad
 \sum_{N\ge1}S_N^{(1)}t^{N-1}
    =\frac{t}{D(t)^2}
    =\sum_{j\ge0}(-1)^j(j+1)(t+2t^2+t^3)t^{3j}.
\]
Since $1/D(t)=(1+t)/(1+t^3)$ its coefficients repeat
$1,1,0,-1,-1,0$. Taking their partial sums, and using
$j=2q-1,2q-1,2q+1$ in the second series for $N=6q,6q+1,6q+5$,
respectively, yields
\[
\begin{array}{c|ccc}
 N&6q&6q+1&6q+5\\ \hline
 S_N^{(0)}&0&1&0\\
 S_N^{(1)}&-4q&-2q&-(2q+2)
\end{array}
\]
(the middle entry is zero also for $q=0$). Thus the limits of the
left side of \eqref{eq:coneMatchIV} in classes $0,1,5$ are
$0,a+b/3,-b/3$, respectively.

\smallskip\noindent\emph{The unit sum on the right.}
Define $b_2(z)=z^{-2}$ on $\Zp^\times$ and $b_2(z)=0$ elsewhere
on $\Zp$. Put
\[
 \mathcal I(z)=\lim_{a'\to\infty}p^{-a'}
       \sum_{j=0}^{p^{a'}-1}b_2(j+z),\qquad
 F(z)=\frac{\mathcal I(0)-\mathcal I(z)}2 .
\]
For completeness, on each residue class of $z$ write $j=pi+u$,
$0\le u<p$. If $z+u$ is a unit, the expansion of
$(z+u+pi)^{-2}$ in $i$ has coefficient of degree $d$ of valuation
at least $d$. Otherwise the whole term is zero. The averages of
$i^d$ over $0\le i<p^{a'-1}$ converge to $B_d$ and have valuations
at least $-1$ uniformly in $a',d$, by the Stirling expansion above:
the average of $\binom{i}{j'}$ over a range of length $L$ is
$\binom{L-1}{j'}/(j'+1)$. Thus the series of averages converges
uniformly in $z$, proving continuity and $\mathcal I(0)=I_2$. The same
argument gives the same limit if the averaging length is
$d' p^{a'}$ for a fixed positive integer $d'$ prime to $p$.

Telescoping gives $\mathcal I(z+1)-\mathcal I(z)=b_2'(z)$, since the difference
of averages is $(b_2(z+p^{a'})-b_2(z))/p^{a'}$. Hence
\[
 F(z+1)-F(z)=
 \begin{cases}z^{-3}&z\in\Zp^\times,\\0&z\in p\Zp.\end{cases}
\]
As this difference is odd, $F(1-z)$ has the same forward
difference as $F(z)$, and $F(1)=F(0)=0$. Density of the
nonnegative integers gives $F(1-z)=F(z)$. For $d=2,3,6$,
summing the defining averages of $\mathcal I(j/d)$ over $0\le j<d$
and using $b_2(i+j/d)=d^2 b_2(di+j)$ gives
\[
 \sum_{j=0}^{d-1}\mathcal I(j/d)=d^3 I_2,\qquad
 \sum_{j=0}^{d-1}F(j/d)=\tfrac12(d-d^3)I_2 .
\]
For $d=2$ this gives $F(1/2)=-3I_2$, and for $d=3$,
$2F(1/3)=-12I_2$. At $d=6$ one obtains
$2F(1/6)+2F(1/3)+F(1/2)=-105I_2$, so $F(1/6)=-45I_2$.

The six residue classes for $c_n^*$ give
$c_n^*-1=-2\mathbf1_{2\mid n}-3\mathbf1_{3\mid n}
 +6\mathbf1_{6\mid n}$. Summing the difference formula for $F$
over the multiples of each divisor, for $M=pN$ we find
\[
 Y(M)=-\tfrac14 F(\lceil M/2\rceil)
      -\tfrac19 F(\lceil M/3\rceil)
      +\tfrac1{36}F(\lceil M/6\rceil).
\]
For $N\equiv0\bmod6$ the three arguments tend to zero, so
\eqref{eq:coneMatchIV} gives $c_4=0$. For $N\equiv\pm1\bmod6$
also $M\equiv\pm1\bmod6$, and $\lceil M/d\rceil$ tends to
$1/d$ or $1-1/d$. By reflection either choice gives the same
limit. Consequently $Y(M)$ tends to
$(3/4+6/9-45/36)I_2=I_2/6$. Such limiting sequences exist in
all three classes, for example $N=6p^{2j},p^{2j},5p^{2j}$.
Now \eqref{eq:coneMatchIV} gives
\[
 a+b/3=-b/3=p^3 I_2/2,\qquad
 a=p^3 I_2,\qquad b=-3p^3 I_2/2 .
\]
The rows $\pi_0(k^2\ell)=(0,0,0,-1,1,-1)$ and
$\pi_0(k^3\ell)=(0,0,0,0,0,1/3)$ from
\cite[\S7.1, after Lemma~7.1]{BlancoZeta} give exactly the stated row.
\end{proof}

\begin{corollary}\label{cor:allparityIV}
For every prime $p\ge5$, multiplier $m\ge1$ and heights $r,s\ge1$,
\[
 H_{A_\zeta,p,r}(m)\equiv H_{A_\zeta,p,s}(m)
          \pmod{p^{\min(r,s)}} .
\]
\end{corollary}
\begin{proof}
Only $p\equiv5\bmod6$ requires an argument. In the notation of
\cite[Lemma~7.6]{BlancoZeta}, the restriction of the negative
eigenfunctional to the two-dimensional space spanned by
$v_1=\pi_0(k^2\ell)$ and $v_2=\pi_0(k^3\ell)$ is proportional to
$\Xi_1-\Xi_5$. The values on $(v_1,v_2)$ are $(1,1/3)$ for
$\Xi_1$ and $(0,-1/3)$ for $\Xi_5$. Their difference annihilates
$v_1-\tfrac32v_2$. Hence, for the column $s_5=G(0)e_5$ of
eigenvalue $-p^3$, Theorem~\ref{thm:constantrowIV} gives
\[
 0=e_0^{\mathsf t}(\Theta(0)-I)s_5
       =(-p^3-1)e_0^{\mathsf t}s_5 .
\]
Thus $e_0^{\mathsf t}s_5=0$. The signed part of
$A_\zeta(mp^j)$ is
$(-1)^j p^{3j}\beta_5(m)e_0^{\mathsf t}G(mp^j)e_5$.
As a series in $z=p^j$ before the sign, it is divisible by $z^4$.
For a direct comparison with the functions $F_h=z^3K_h$ above,
put $j=r-1$ and use the expression for $D_p(mp^j)$. The signed
contribution to this expression is $(-1)^j$ times
\[
 z^3\beta_5(m)\left(-p^3 e_0^{\mathsf t}G(pmz)e_5
   -(1+p^3 c_p m^3z^3)e_0^{\mathsf t}G(mz)e_5\right).
\]
It has no cubic coefficient. The unsigned contribution is the
same on both parities, and the expressions agree with $p^4F_h(z)$
on the respective subsequences $z=p^j$, hence identically by the
power-series identity principle. This proves $K_0(0)=K_1(0)$.
The comparison then follows from the preceding argument for the
two limits. The vanishing concerns the leading signed coefficient,
without any assertion that the entire signed series vanishes.
\end{proof}

\subsection{Transfer in the multiplier and exact precision at five}
\label{sec:sharpfive}
Here $u(m)=A_\zeta(m)$ and $\mathcal H_r(m)=H_{A_\zeta,p,r}(m)$.
For $1\le r<s$ define the next quotient
\[
 E_{r,s}(m)=p^{-r}\bigl(\mathcal H_r(m)-\mathcal H_s(m)\bigr)\in\Zp .
\]
We first control its dependence on the multiplier. The argument
works even at digits where $u$ is not a unit.

\begin{proposition}\label{prop:nextdigit}
Let $p\ge5$ be prime. For $T=\mathcal H_r$ or $E_{r,s}$ and nonnegative
integers $m,n,t$, one has
\begin{align}
 u(n)T(m)&\equiv u(m)T(n)\pmod{p^b}
       &&(m\equiv n\bmod p^b,\ b\ge1),\label{eq:wedge-digit}\\
 T(a+pt)&\equiv u(t)T(a)\pmod p
       &&(0\le a<p).\label{eq:plain-digit}
\end{align}
Modulo $p$, $E_{1,s}$ is independent of $s>1$. For $s>r\ge2$,
$E_{r,s}$ modulo $p$ depends on the heights only through the
parity of $r$.
\end{proposition}
\begin{proof}
Use the column $V$ and the shift matrix $R$ of
\cite[Table~1 and Corollary~5.5]{BlancoZeta}. It satisfies
$V(x+1)=R(x)V(x)$ for every integer $x\ge0$, and its entries are
integer polynomials divided by powers of $x+1$.
Let $e_i$ be the coordinate columns numbered from zero. Put
\[
 M_a(x)=R(px+a-1)\cdots R(px)\Theta(x),
\]
with the product of shifts empty for $a=0$. We have
$V(a+pt)=M_a(t)V(t)$. The denominators in each shift are powers
of $px+i$ with $1\le i\le a<p$, so their inverses have integral
restricted expansions, constant modulo $p$. By
\cite[Theorem~6.2]{BlancoZeta}, $\Theta(x)\equiv e_0e_0^{\mathsf t}$
coefficientwise modulo $p$. Since $V(0)=e_0$, it follows that
\begin{equation}\label{eq:digit-M}
 M_a(x)\equiv V(a)e_0^{\mathsf t}\pmod p,\qquad
 M_a(x)-M_a(y)\in p(x-y)M_6(\Zp)\quad(x,y\in\Zp).
\end{equation}
Indeed every nonconstant coefficient is divisible by $p$, and
$x^d-y^d$ is divisible by $x-y$. In particular
$V(a+pt)\equiv V(a)u(t)\pmod p$.

If $m\equiv n\bmod p^b$, all two-row minors of $(V(m),V(n))$
belong to $p^b\Zp$. For $b=0$ this just asserts integrality.
For the induction write $m=a+px$, $n=a+py$ with
$x\equiv y\bmod p^{b-1}$. Modulo $p^b$ we may use the same
matrix $M_a(x)$ on both columns by \eqref{eq:digit-M}. Each
resulting minor is a sum of products of a two-row, two-column
minor of $M_a(x)$ and the corresponding minor of $(V(x),V(y))$.
The first factor vanishes modulo $p$ by the rank bound in
\eqref{eq:digit-M}, and the second vanishes modulo $p^{b-1}$
by induction. Taking one row to be row zero gives
\begin{equation}\label{eq:projective-V}
 u(n)V(m)-u(m)V(n)\in p^b\Zp^6 .
\end{equation}

We explain why dividing by the powers in the definition of $E_{r,s}$
preserves this precision. Write $h_j=(j-1)\bmod2$. In the following
argument the second variable of $K_h(z;m)$ records the multiplier.
By the integral choice of $G$ in
\cite[proof of Proposition~9.1 and Theorem~8.6]{BlancoZeta},
$G(0)$ has unit determinant and
$\det G(y)=\det G(0)\exp(y\log 27)$. The inverse belongs to the
same integral restricted ring by the adjugate formula, since
$\log 27\in p\Zp$ for the $p$-adic logarithm and
$\exp(-y\log27)$ is restricted. Form the row
\[
 \mathcal R_h(z,y)=J(yz)G(yz)
       \operatorname{diag}(\epsilon_i^h z^{w_i})G(y)^{-1}
       \in\Zp\langle z,y\rangle^{1\times6}.
\]
The two-variable ring consists of integral series whose coefficients
tend to zero as the total degree tends to infinity. Let $\mathcal K_h$
and $\mathcal L_h$ be obtained from this row by dropping respectively
the first three and the first four coefficients in $z$ and shifting
the remaining degrees down by three and four. These operations require
no division of coefficients. Since $\mathcal R_h(z,m)V(m)=F_h(z)$
has order at least three, we obtain
\[
 K_h(z;m)=\mathcal K_h(z,m)V(m),\qquad
 L_h(z;m):=\frac{K_h(z;m)-K_h(0;m)}z
            =\mathcal L_h(z,m)V(m).
\]
At $m=0$, $G(0)e_0=e_0$ and $J(0)e_0=D_p(0)/p^4=0$.
Thus these formulas hold there as well.

The identity $K_0(0;m)=K_1(0;m)$ now yields
\begin{align}
 \mathcal H_r(m)&=c_p m^3 u(mp^{r-1})+pK_{h_r}(p^{r-1};m),\notag\\
 E_{r,s}(m)&=-c_p m^3\sum_{j=r}^{s-1}p^{3j-r}\mathcal H_j(m)
             +L_{h_r}(p^{r-1};m)
             -p^{s-r}L_{h_s}(p^{s-1};m).\label{eq:E-integral}
\end{align}
Indeed the first term in the second line comes from expanding
$u(mp^{s-1})-u(mp^{r-1})$ as a sum of successive differences.
By iterating $\Theta$, $u(mp^{r-1})$ is an integral restricted
row evaluated at $m$ times $V(m)$. Hence each $T$ in the statement
is of the form $W(m)V(m)$ with an integral restricted row $W$.
Since $W(m)-W(n)$ is divisible by $m-n$, \eqref{eq:projective-V}
gives \eqref{eq:wedge-digit}, and the congruence for $V(a+pt)$
gives \eqref{eq:plain-digit}. Finally $3j-r\ge2r$ and $s-r\ge1$.
Only $L_{h_r}(p^{r-1};m)$ survives modulo $p$ in
\eqref{eq:E-integral}. Its argument reduces to $1$ at $r=1$ and
to $0$ thereafter.
\end{proof}

\begin{theorem}\label{thm:sharpfive}
Let $p=5$. For every $s\ge2$ there is a unique
$\alpha_s\in1+5\mathbb Z_5$ such that the following formula holds
simultaneously for every $m\ge1$ and $1\le r<s$, with $t=v_5(m)$.
\[
 v_5\bigl(\mathcal H_r(m)-\mathcal H_s(m)\bigr)=
 \begin{cases}
 r+4t,&r+t\ge2,\\
 1+v_5(m-\alpha_s),&r=1,\ t=0 .
 \end{cases}
\]
One has $\alpha_2\equiv16\bmod25$ and $\alpha_s\equiv21\bmod25$
for $s\ge3$. For $2\le s<s'$ one has
$v_5(\alpha_s-\alpha_{s'})=s-1$. In particular the comparison
modulus of Corollary~\ref{cor:allparityIV} is best possible
uniformly in $m$ at every pair of distinct heights for $p=5$.
\end{theorem}
\begin{proof}
\emph{The first residues.}
The five initial values of $u$ modulo five are $1,3,2,4,4$.
The first coordinate of \eqref{eq:digit-M} gives
$u(a+5x)\equiv u(a)u(x)\bmod5$, so induction on the number of
digits proves that $u(m)$ is always a unit. The first table gives
$\mathcal H_1,\mathcal H_2$ modulo $125$, $\mathcal H_3,\mathcal H_4$ modulo $625$ and the indicated
$E$'s modulo $5$.
\[
\begin{array}{c|rrrr|rrr}
m&\mathcal H_1&\mathcal H_2&\mathcal H_3&\mathcal H_4&E_{1,2}&E_{2,3}&E_{3,4}\\ \hline
1&87&37&562&437&0&4&1\\
2&9&14&214&464&4&2&3\\
3&92&122&297&47&4&3&2\\
4&124&104&329&454&4&1&4
\end{array}
\]
For instance $(37-562)/25=-21\equiv4\bmod5$ and
$(562-437)/125=1$. By Proposition~\ref{prop:nextdigit} the last
two columns cover all $r\ge2$ on units, and the third from last
covers $r=1$ on units outside $1+5\mathbb Z_5$. For $m=5^t m_0$
with $5\nmid m_0$, the definition gives
$\mathcal H_r(m)=5^{3t}\mathcal H_{r+t}(m_0)$. Subtracting the corresponding
identity for $s$ gives $3t+(r+t)=r+4t$ whenever $r+t\ge2$.

\emph{The exceptional digit.}
Define the two functions on nonnegative integers by
\[
 X(m)=V(m)/u(m),\qquad Y_s(m)=E_{1,s}(m)/u(m).
\]
They extend uniquely to $1$-Lipschitz
functions on $\mathbb Z_5$ by \eqref{eq:projective-V} and
\eqref{eq:wedge-digit}. Here $1$-Lipschitz means that congruence
of inputs modulo $5^b$ implies congruence of outputs modulo $5^b$
for every $b$. We extend the ratios only. By \eqref{eq:E-integral}
there is an integral restricted row $W_s$ with $Y_s=W_s X$.
Set $P=e_0e_0^{\mathsf t}$ and $D_*=\operatorname{diag}(0,1,1,0,0,0)$.
By \cite[Theorem~6.2 and Table~1]{BlancoZeta},
\[
 \Theta(x)=P+5D_*+25T_*(x),\qquad
 R(5x)=R(0)+5xR'(0)+25R_*(x),
\]
where both remainders are integral restricted matrices. The second
expansion follows by expanding $(1+5x)^{-i}$ in the shift.
Since $X_0=1$, the column $U(x)=M_1(x)X(x)$ satisfies
\[
 U(x)=V(1)+5xR'(0)e_0+5R(0)D_*X(x)+25U_*(x)
\]
with $U_*$ integral and $1$-Lipschitz. Its first coordinate
$U_0(x)$ is $3$ modulo five. At nonnegative integers, then by
continuity everywhere, $X(1+5x)=U(x)/U_0(x)$.

For clarity, $W_s(1+5x)=W_s(1)+5xW_s'(1)+25W_{s,*}(x)$ with
integral restricted remainder by the binomial theorem. The constant
$W_s(1)V(1)=E_{1,s}(1)$ is divisible by five by the first table.
Furthermore $U_0=3+5d(x)$ with $d$ integral and $1$-Lipschitz, so
$U_0^{-1}=1/3-5d/(3U_0)$ has a remainder with the same property
after division by five. Multiplying out $W_s(1+5x)U(x)/(5U_0(x))$
therefore gives
\begin{equation}\label{eq:Ylinear}
 Z_s(x):=\frac{Y_s(1+5x)}5
 =b_s+d_s x+f_s X_1(x)+g_s X_2(x)+5\rho_s(x),
\end{equation}
where $\rho_s$ is integral and $1$-Lipschitz. More explicitly, the
four coefficients may be taken to be
\[
 \frac{W_s(1)V(1)}{15},\quad
 \frac{W_s'(1)V(1)+W_s(1)R'(0)e_0}{3},\quad
 \frac{W_s(1)R(0)e_1}{3},\quad
 \frac{W_s(1)R(0)e_2}{3}.
\]
Products of integral $1$-Lipschitz functions retain this property,
as do reciprocals of those with unit values by subtraction of
fractions. This accounts for all discarded products in the expansion.

In the next table the middle three columns are $\mathcal H_j(1+5x)$
modulo $125$. All other entries are reduced modulo five.
\[
\begin{array}{c|rrr|rrr|rr}
 x&u(x)&X_1(x)&X_2(x)&\mathcal H_1&\mathcal H_2&\mathcal H_3&Z_2&Z_3\\ \hline
 0&1&0&0&87&37&62&4&2\\
 1&3&1&4&86&111&61&1&4\\
 2&2&3&1&124&49&99&3&1\\
 3&4&0&4&108&108&83&0&3\\
 4&4&3&1&8&33&8&2&0
\end{array}
\]
Here are exact reproduction steps for both tables. Starting at
$u(0)=1,u(1)=3$, for $n=1,\ldots,2624$ compute
\[
 u(n+1)=\frac{(2n+1)(9n^2+9n+3)u(n)+27n^3u(n-1)}{(n+1)^3}
\]
in integers by \eqref{z:eq:zeta-rec}. For each required $(m,j)$
subtract the entries at $5^jm$ and $5^{j-1}m$ and divide exactly
by $5^{3j}$ before reducing. The largest index is
$\max(4\cdot5^4,21\cdot5^3)=2625$. For $X_1,X_2$ multiply the
summand of \eqref{z:eq:zeta-sum} by $j,i$, respectively, sum and
divide by $u(x)$ modulo five. For $Z_s$ use
$(\mathcal H_1-\mathcal H_s)/25$ times the inverse of $3u(x)$ modulo five. For
example at $x=1$, $(86-111)/25=-1$ and $3u(1)\equiv4$, giving
$Z_2(1)\equiv1$. By Corollary~\ref{cor:allparityIV},
$\mathcal H_s-\mathcal H_3$ is zero modulo $125$ for $s\ge3$, so $Z_s\equiv Z_3$
modulo five.

The determinant of the first four rows of $(1,x,X_1,X_2)$ using
the displayed representatives is $-29$, a unit. Thus the last
columns uniquely determine all four coefficients of
\eqref{eq:Ylinear} modulo five. They are $(4,2,0,0)$ for $s=2$
and $(2,2,0,0)$ for $s\ge3$. In particular
\[
 Z_s(x)=b_s+2x+5\widetilde\rho_s(x)
\]
for another integral $1$-Lipschitz function. Subtracting at two
arguments shows $v_5(Z_s(x)-Z_s(y))=v_5(x-y)$ for $x\ne y$:
the remainder has valuation at least $1+v_5(x-y)$. This map
induces an injection, hence a bijection, on each finite ring
$\mathbb Z/5^b\mathbb Z$. Its unique roots at successive precisions
are compatible and determine a unique zero $x_s\in\mathbb Z_5$.
The first digits are $x_2\equiv3$ and $x_s\equiv4$ for $s\ge3$.
With $\alpha_s=1+5x_s$ we obtain
\[
 v_5(Y_s(1+5x))=1+v_5(x-x_s)=v_5(1+5x-\alpha_s).
\]
Multiplication by $5u(m)$ proves the valuation law on this disc.
On the other unit discs both $Y_s$ and $m-\alpha_s$ are units.
The isometry also proves uniqueness from the values at positive
integers, which are dense in the disc.

Finally, for $2\le s<s'$ and integer $m\equiv1\bmod5$,
$Y_{s'}(m)-Y_s(m)=(\mathcal H_s(m)-\mathcal H_{s'}(m))/(5u(m))$ has valuation
$s-1$ by the first case. This valuation persists on the whole
disc by continuity, since $5^{s-1}\mathbb Z_5^\times$ is closed.
At $m=\alpha_s$ it gives $v_5(\alpha_s-\alpha_{s'})=s-1$.
The choice $m=2$ gives exact valuation $r$ for every $r<s$.
\end{proof}

\begin{corollary}\label{cor:five-classes}
For $s\ge2$ and $b\ge1$, among positive integers $m$ prime to five,
$v_5(\mathcal H_1(m)-\mathcal H_s(m))\ge1+b$ holds on exactly one class modulo $5^b$.
Its relative natural density is $1/(4\cdot5^{b-1})$. None of the
$\alpha_s$ is a positive integer.
\end{corollary}
\begin{proof}
The theorem gives precisely $m\equiv\alpha_s\bmod5^b$, one of
$4\cdot5^{b-1}$ unit classes. For the last claim, positivity of the
binomial sum and the recurrence give $u(n+1)\ge3u(n)$ since
$(2n+1)(9n^2+9n+3)-3(n+1)^3=15n^3+18n^2+6n$.
For $j\ge1$ and $m\ge1$ this gives
$u(5^{j+1}m)-u(5^jm)\ge(3^{4\cdot5^jm}-1)u(5^jm)>
125(u(5^jm)-u(5^{j-1}m))$. Thus $\mathcal H_{j+1}(m)>\mathcal H_j(m)$.
\end{proof}

\subsection{The fourth coefficient of the signed series}
\label{sec:signedfour}
For $p\ge5$ and $m\ge1$ write the two restricted series of
\cite[Theorem~A, (27)]{BlancoZeta} as
\[
 \Phi_m(z)=\sum_{a\ge0}\gamma_a^+(m)z^a,\qquad
 \Psi_m(z)=\sum_{a\ge0}\gamma_a^-(m)z^a,\qquad
 u(mp^j)=\Phi_m(p^j)+(-1)^j\Psi_m(p^j).
\]
The comparison in Corollary~\ref{cor:allparityIV} extends
\cite[Observation~10.2]{BlancoZeta} to all primes $p\ge5$,
multipliers and heights. We can also prove the coefficient bound
proposed there and determine where the sign first appears at five.

\begin{corollary}\label{cor:signedfour}
For every $p\ge5$ and $m\ge1$, both $\gamma_a^\pm(m)$ belong to
$p^4\Zp$ for every $a\ge4$. At $p=5$, putting $t=v_5(m)$, we have
\[
 v_5(\gamma_4^-(m))=4+4t,\qquad
 v_5(\gamma_4^+(m))\ge5+4t .
\]
In particular $\Psi_m$ has order exactly four at zero for every
positive multiplier at this prime.
\end{corollary}
\begin{proof}
Suppress $m$ in the coefficients and put $q=p^3c_p m^3$.
For $j\equiv h\bmod2$ the formula for $D_p(mp^j)$ gives at $z=p^j$
\[
 p^4 F_h(z)=\Phi_m(pz)-(1+qz^3)\Phi_m(z)
     -(-1)^h\bigl(\Psi_m(pz)+(1+qz^3)\Psi_m(z)\bigr).
\]
The minus sign comes from increasing $j$ by one. Each identity
holds as a series since its evaluation points accumulate at zero.
Taking half the sum and half the difference for $h=0,1$ shows that
\[
 (p^a-1)\gamma_a^+-q\gamma_{a-3}^+,\qquad
 -(p^a+1)\gamma_a^--q\gamma_{a-3}^-
 \quad\text{belong to }p^4\Zp\quad(a\ge4).
\]
Both coefficients of index $a-3\ge1$ belong to $p^3\Zp$ by
\cite[Theorem~A]{BlancoZeta}, so the terms involving $q$ lie in
$p^6\Zp$. The factors $p^a\pm1$ are units, proving the bound.

The coefficients of degrees one and two vanish by the same theorem,
and $\gamma_3^-=0$ by the proof of Corollary~\ref{cor:allparityIV}.
Subtracting at consecutive heights gives
\[
 \mathcal H_r(m)=\frac{p^3-1}{p^3}\gamma_3^+
 +\sum_{a\ge4}p^{(r-1)(a-3)-3}
 \bigl((p^a-1)\gamma_a^++(-1)^r(p^a+1)\gamma_a^-\bigr).
\]
In $E_{r,s}(m)$ the constant cancels. After division by $p^r$,
the terms of index $a\ge4$ from the two heights have valuations
at least $(r-1)(a-4)$ and $s-r+(s-1)(a-4)$, respectively. Hence
for $2\le r<s$,
\[
 E_{r,s}(m)\equiv-\gamma_4^+/p^4+(-1)^r\gamma_4^-/p^4\pmod p .
\]
At five the first table in the proof of Theorem~\ref{thm:sharpfive}
gives $E_{2,3}(a)\equiv-a^3$ and $E_{3,4}(a)\equiv a^3$ for
$1\le a\le4$. For $m=a+5x$ in these classes, \eqref{eq:plain-digit}
multiplies both residues by the unit $u(x)$. Adding and subtracting
the two congruences gives $\gamma_4^+/5^4\equiv0$ and
$\gamma_4^-/5^4\equiv-a^3u(x)\not\equiv0\bmod5$.
Finally write $m=5^t m_0$ with $5\nmid m_0$. Replacing $j$ by $j+t$
in the interpolation of $u(m_0 5^j)$ gives
\[
 \Phi_m(z)=\Phi_{m_0}(5^t z),\qquad
 \Psi_m(z)=(-1)^t\Psi_{m_0}(5^t z).
\]
Indeed the sum and difference of the two proposed series agree
with the original ones on the even and odd subsequences, respectively.
Comparing fourth coefficients adds $4t$ to each valuation.
\end{proof}

\subsection{Uniform precision and the limiting defect}\label{sec:limit}
The estimate improves with the valuation of the multiplier. This
also makes it possible to compare a finite height with the entire
limiting sequence.
\begin{theorem}\label{thm:limitIVA}
Let $L=A_\delta$ or $A_\zeta$, let $p\ge5$ be a prime and write
$m=p^t u\ge1$, $p\nmid u$. For every $1\le r<s$,
\begin{equation}\label{eq:levelGain}
 H_{L,p,r}(m)-H_{L,p,s}(m)\in p^{r+4t}\Zp.
\end{equation}
There is a limit $H_{L,p,\infty}(m)\in\Zp$, and
\eqref{eq:levelGain} holds also for $s=\infty$. Moreover,
\[
 H_{L,p,\infty}(p^t u)=p^{3t}H_{L,p,\infty}(u).
\]
For $L=A_\zeta$ the limit equals
$(1-p^{-3})\gamma_3^+(m)$ in the notation of
Section~\ref{sec:signedfour}.
\end{theorem}
\begin{proof}
Both indices in the numerator increase their effective height by $t$.
Keeping track of the normalization gives
\[
 H_{L,p,r}(m)=\frac{L(p^{r+t}u)-L(p^{r+t-1}u)}{p^{3r}}
             =p^{3t}H_{L,p,r+t}(u).
\]
Theorem~\ref{thm:uniformIV} and Corollary~\ref{cor:allparityIV}
give precision $p^{r+t}$ at $u$ for the pair $r+t,s+t$.
Multiplication by $p^{3t}$ gives \eqref{eq:levelGain}.
As $r$ tends to infinity its right-hand ideal decreases to zero.
Completeness gives the limit, and closedness of $p^{r+4t}\Zp$
gives the claim for $s=\infty$. Passing to the limit in the
rescaling identity proves the asserted homogeneity.

For the last claim the series of Section~\ref{sec:signedfour}
have zero linear and quadratic coefficients, and the signed series
has zero constant and cubic coefficients as well. In fact the identities
for $p^4F_h$ there have zero coefficients below degree three. Their
sum forces $(p^a-1)\gamma_a^+=0$ for $a=1,2$, and their difference
forces $(p^a+1)\gamma_a^-=0$ for $a=0,1,2$. The signed cubic vanishes
by Corollary~\ref{cor:allparityIV} and its proof. The constant terms
of the unsigned series cancel. Its cubic term contributes
\[
 \frac{\gamma_3^+(m)(p^{3r}-p^{3(r-1)})}{p^{3r}}
             =(1-p^{-3})\gamma_3^+(m).
\]
For $a\ge4$ either sign at either height has valuation at least
$4+(r-1)a-3r\ge r$ after division, by Corollary~\ref{cor:signedfour}.
For each $r$ the tails converge by restrictedness, hence their sums
belong to $p^r\Zp$ and tend to zero with $r$.
\end{proof}

\begin{corollary}\label{cor:limitfive}
For $p=5$ and $L=A_\zeta$, write $\mathcal H_\infty(m)=H_{L,5,\infty}(m)$.
There is a unique $\alpha_\infty\in1+5\mathbb Z_5$ satisfying
$v_5(\alpha_s-\alpha_\infty)=s-1$ for every $s\ge2$.
It is $21$ modulo $25$. For $t=v_5(m)$ and $m\ge1$,
\[
 v_5(\mathcal H_r(m)-\mathcal H_\infty(m))=
 \begin{cases}
 r+4t,&r+t\ge2,\\
 1+v_5(m-\alpha_\infty),&r=1,\ t=0 .
 \end{cases}
\]
At height one, among positive integers prime to five, the relative
natural density at value $1$ is $3/4$ and at $1+b$ is $5^{-b}$ for
$b\ge1$. At each $r\ge2$, among all positive integers, the density at
$r+4t$ is $4/5^{t+1}$ for $t\ge0$.
\end{corollary}
\begin{proof}
Theorem~\ref{thm:sharpfive} gives
$v_5(\alpha_s-\alpha_{s'})=s-1$ whenever $2\le s<s'$. Thus
$(\alpha_s)$ is Cauchy. For fixed $s$, the set of points at
valuation distance $s-1$ from $\alpha_s$ is closed, being the
difference of two clopen balls. The limit has exactly this distance
and reduces to $21$ modulo $25$ by the residue for $s\ge3$.
Two candidates would agree modulo $5^{s-1}$ for every $s$, proving
uniqueness.

When $r+t\ge2$, the valuations for finite $s>r$ all equal $r+4t$,
so the same closed-set argument applies. If $r=1$, $t=0$ and
$b=v_5(m-\alpha_\infty)<\infty$, then for $s-1>b$ the two terms
of $m-\alpha_s=(m-\alpha_\infty)+(\alpha_\infty-\alpha_s)$
have unequal valuations. This gives $v_5(m-\alpha_s)=b$ and
the stated formula. If $m=\alpha_\infty$, the valuation at finite
height $s$ equals $1+(s-1)=s$ and the limiting difference is zero.
We need no assumption about whether $\alpha_\infty$ is an integer.

Among units, the condition $v_5(m-\alpha_\infty)\ge b$, for
$b\ge1$, selects one of $4\cdot5^{b-1}$ classes. Subtracting the
tail at $b+1$ gives
\[
 \frac{1}{4\cdot5^{b-1}}-\frac{1}{4\cdot5^b}=5^{-b}.
\]
The complementary classes modulo five give $1-1/4=3/4$ at value one.
For $r\ge2$ the condition $v_5(m)=t$ has density
$5^{-t}-5^{-t-1}=4/5^{t+1}$, giving the last assertion.
\end{proof}

\section{Arbitrary test functions on the coarse digit cells}
Here $p\ge5$ and $n\ge1$. Retain the weight $\mathcal W_n$, the domain
$\mathcal D_n$, the certificates $R_a,R_b$ and the functions $F_n,P_\zeta$
from Sections~11--12. Put $m=\lfloor(n+1)/2\rfloor$ and define
\[
 \mathcal S_n=\mathcal D_n\cup\{(a,-1):1\le a\le m\}.
\]
For any function $u:\mathcal S_n\to\mathbb Z_p$, let
\[
 J_n(u)=\sum_{(a,b)\in\mathcal D_n}\mathcal W_n(a,b)u(a,b).
\]
In the fine sum defining $A_\zeta(pn)$, attach to the term indexed by
$(k,\ell)$ the factor $u(n-j,i+j-n)$ with
$j=\lfloor k/p\rfloor$, $i=\lfloor\ell/p\rfloor$.
Denote this weighted sum by $J_{pn\to n}(u)$. The fine support has
$i+j\ge n-1$. Its extra cells with $i+j=n-1$ are exactly
$(a,b)=(a,-1)$ in $\mathcal S_n$. For $1\le a\le m$ write
\[
 L_{n,a}=\tfrac13 a^2(n-a+1)
 \binom n{n-a}^2\binom n{a-1}\binom{n-a}{a-1}.
\]
A binomial coefficient with lower index greater than the upper index
is understood to be zero.

\begin{theorem}[Weighted local law and weighted boundary flux]\label{th:ivweight}
The following congruence holds simultaneously for all $u$:
\begin{align}
 J_{pn\to n}(u)-J_n(u)
 \equiv p^3B_{p-3}\bigg(&
 \sum_{(a,b)\in\mathcal D_n}\mathcal W_n(a,b)
 P_\zeta(n;a+b,n-a)u(a,b)\notag\\
 &+\sum_{a=1}^{m}L_{n,a}u(a,-1)\bigg)\pmod{p^4}.
 \label{eq:localtest}
\end{align}
There is an exact expression for its departure from the scalar profile.
Let $e_a=(1,0)$, $e_b=(0,1)$ and $X_d(y)=\mathcal W_n(y)R_d(y)$ for
$d=a,b$ and $y\in\mathcal D_n$. On the upper face define
$Y_{n,a}=\operatorname{Reg}X_b(a,n+1-2a)$, using the cancellation in
Lemma~\ref{z:lem:flux}. Write $b_a=n+1-2a$. Explicitly,
\[
 Y_{n,a}=\tfrac13a^2(a+b_a)\binom na^2\binom n{a+b_a}\binom{n+b_a}{b_a},
\]
since on that face the regularized factor $\binom{n-a}{a+b}/(n-2a-b+1)$ is $1/(a+b)$. The expression in
parentheses in \eqref{eq:localtest}, plus $4n^3J_n(u)/9$, equals
\begin{align*}
 &\sum_{d\in\{a,b\}}\,
 \sum_{\substack{y\in\mathcal D_n\\y-e_d\in\mathcal D_n}}
 X_d(y)\,[u(y-e_d)-u(y)]\\
 &+\sum_{a=1}^{\lfloor n/2\rfloor}
    L_{n,a}[u(a,-1)-u(a,0)]\\
 &+\sum_{a=1}^{\lfloor n/2\rfloor}
   Y_{n,a}[u(a,b_a-1)-u(a-1,b_a)]\\
 &+\mathbf1_{2\nmid n}\,L_{n,m}[u(m,-1)-u(m-1,0)] .
\end{align*}
All differences in the last three lines involve values in $\mathcal S_n$.
\end{theorem}

\begin{proof}
Multiply the local expansions of Lemma~\ref{z:lem:local} by their common
cell value $u(n-j,i+j-n)$ before summing over the two residues. On the
interior, the four sums are exactly the four contributions to
\eqref{z:eq:P}. The term with the rational factor
$(i+j+1)/(i+j+1-n)$ is interpreted before division as the binomial
$\binom{i+j+1}{n}$ in place of $\binom{i+j}{n}$, so this step
is valid even if $p\mid i+j+1-n$. On $i+j=n-1$ only the sector with
a carry survives and contributes $L_{n,a}$ times $u(a,-1)$.
This proves \eqref{eq:localtest}. It also proves that its coefficient of
$p^3B_{p-3}$ is $p$-integral.

For the exact formula, recall $F_n=P_\zeta+4n^3/9$. Multiply the
certificate \eqref{z:eq:WZ} by $\mathcal W_n(y)u(y)$ and sum over sources
$y\in\mathcal D_n$. An interior edge ending at $y$ contributes
$X_d(y)u(y-e_d)$ from its source and $-X_d(y)u(y)$ at its target. Along
the lower side $b=0$ the missing incoming edge leaves
$-L_{n,a}u(a,0)$; adding the digit face gives the second line.
The lower side $a=0$ has zero flux. At a common upper target
$(a,b_a)$ with $1\le a\le\lfloor n/2\rfloor$, the two incoming regularized
values are $Y_{n,a}$ and $-Y_{n,a}$, from the $b$- and $a$-directions,
respectively. Their source values give the third line. The other upper
face and the vertex $a=0$ have zero flux by Lemma~\ref{z:lem:flux}.
For odd $n$ there is one remaining outgoing $a$-edge, with target $(m,0)$
and source $(m-1,0)$. Its regularized value is $-L_{n,m}$. Adding the
term $L_{n,m}u(m,-1)$ completes the formula.
\end{proof}

Constant tests make all four lines vanish and recover the scalar theorem.
The local law also determines each cell separately by taking a point
indicator, and applies in particular to any polynomial in the two coarse
indices with integral coefficients. The boundary is required even at
$n=1$: give $(1,-1)$ value one and all interior cells value zero. Then
$J_1(u)=0$ while the coefficient in \eqref{eq:localtest} is
$L_{1,1}=1/3$. At $p=5$ its contribution $5^3B_2/3=125/18$ has
valuation exactly three. Thus a scalar multiple of $J_n(u)$ cannot
replace the weighted boundary formula for all tests.

The supplementary program \texttt{verify\_weighted\_flux.py} checks the exact identity for every point indicator at $1\le n\le30$ and the local congruence for every point indicator at $1\le n\le9$ and $p=5,7,11,13$.

\subsection{Polynomial weights on the original fine indices}
Let $f\in\mathbb Z_p[X,Y]$. Compare the two tests on a common scale:
\[
 \mathfrak D_{p,n}(f)=
 \sum_{\ell\le k\le pn}\mathcal T_{pn}(k,\ell) f(k,\ell)
 -\sum_{0\le i\le j\le n}W_n(i,j)f(pj,pi).
\]
The first sum has $0\le\ell$ and $k+\ell\ge pn$. Off the coarse support
$W_n=0$. For $0\le i\le j\le n$ let
$M_{ij}=\binom nj^2\binom ni\binom ji$ and
$\partial_{ji}=j\partial_X+i\partial_Y$.
For $r\ge1$ let $H_{r-1}=\sum_{1\le t<r}1/t$, with $H_0=0$. Define
\begin{align*}
 U_{ij}(f)&=\sum_{r=1}^{p-1}\left\{
 \frac{f(r,0)+p(\partial_{ji} f)(r,0)}{r^2}
 +pf(r,0)\left[(i-n)\frac{H_{r-1}}{r^2}
                 +\frac{i+n-2j}{r^3}\right]\right\},\\
 V_{ij}(f)&=\sum_{s=1}^{p-1}\left\{
 \frac{f(0,s)+p(\partial_{ji} f)(0,s)}{s^2}
 +pf(0,s)\left[-j\frac{H_{s-1}}{s^2}
                 +\frac{n-2i}{s^3}\right]\right\},\\
 C_c(f)&=\sum_{\substack{1\le s\le r<p\\\lfloor(r+s)/p\rfloor=c}}
       \frac{(-1)^{s-1}}{r^2s}\binom rs f(r,s)\qquad(c=0,1).
\end{align*}

\begin{proposition}[Fine polynomial tests and the loss of one digit]
\label{prop:fineiv}
For each $p\ge5$, $n\ge1$ and $f\in\mathbb Z_p[X,Y]$,
\begin{align*}
 \mathfrak D_{p,n}(f)\equiv{}&
 -\tfrac13p^3B_{p-3}f(0,0)\sum_{i,j} W_n(i,j)\Phi(n;i,j)\\
 &+p^2\sum_{i,j}W_n(i,j)
     \bigl((n-j)^2 U_{ij}(f)+(n-i)(j-i)V_{ij}(f)\bigr)\\
 &+p^3\sum_{i,j}M_{ij}(n-j)^2(n-i)
       \sum_{c=0}^1\binom{i+j+c}{n}C_c(f)\pmod{p^4},
\end{align*}
where each sum over $i,j$ uses $0\le i\le j\le n$.
In particular $\mathfrak D_{p,n}(f)\in p^3\mathbb Z_p$ for \emph{every}
$n\ge1$ if and only if
\[
 \sum_{d\equiv2\bmod(p-1)}[X^d]f(X,0)\equiv0,\qquad
 \sum_{d\equiv2\bmod(p-1)}[Y^d]f(0,Y)\equiv0\pmod p .
\]
All affine weights and all monomials divisible by $XY$ satisfy these
conditions. For $f=X^2$, $n=2$, the defect is
$-8p^2\bmod p^3$. For $f=Y^2$, $n=1$, it is $-p^2\bmod p^3$.
\end{proposition}

\begin{proof}
In the multiple sector the subtraction leaves the term involving $\Phi$;
as it already has a factor $p^3$, $f(pj,pi)$ may be replaced by $f(0,0)$.
In the sector with $r>0$ and $s=0$, polynomial expansion gives
$f(pj+r,pi)\equiv f(r,0)+p(\partial_{ji} f)(r,0)\bmod p^2$.
Substitution in Lemma~\ref{z:lem:local} gives $U_{ij}$.
For $r=0$, $s>0$, the same expansion at $(0,s)$ gives $V_{ij}$.
For two nonzero residues, the term is already divisible by $p^3$, so
one may use just $f(r,s)\bmod p$. The two carry cases give $C_0,C_1$
and the binomials in the last line. In particular the case $i+j=n-1$
occurs in the $c=1$ summand.

Let $A(n)=\sum W_n(i,j)(n-j)^2$ and
$B(n)=\sum W_n(i,j)(n-i)(j-i)$. Reducing the displayed identity after
division by $p^2$ yields
\[
 \mathfrak D_{p,n}(f)/p^2\equiv
 A(n)\sum_{r=1}^{p-1}f(r,0)r^{-2}
 +B(n)\sum_{s=1}^{p-1}f(0,s)s^{-2}\pmod p .
\]
The sum of $r^{d-2}$ on $\mathbb F_p^\times$ is $-1$ if
$d\equiv2\bmod(p-1)$ and zero otherwise. This proves sufficiency.
For $n=1$, the only possible $j$ is one, giving $A(1)=0$.
The point $(i,j)=(0,1)$ is the single contributor to $B(1)$, with
weight one. Hence $B(1)=1$, forcing the condition on $f(0,Y)$.
For $n=2$, the only contributor to $A(2)$ is $(i,j)=(1,1)$, with
$W_2(1,1)=8$. As $8$ is a unit, $A(2)=8$ forces the condition on
$f(X,0)$. Those same two indices give the stated quadratic examples.
\end{proof}

\section*{Code and reproducibility}
The programs and the recorded outputs are deposited at Zenodo,
\href{https://doi.org/10.5281/zenodo.25642275}{doi:10.5281/zenodo.25642275}.
The files of this article are in the directory \texttt{liu\_conjecture\_6\_2/} of that
archive, and the paths below are relative to it.

The script \texttt{verify\_zero\_moments.py} expands both polynomial
certificates of Lemma~\ref{lem:nullIV} after clearing the common
denominator. It also checks the five sums for $0\le n\le100$ by
direct integer arithmetic.

The exact-arithmetic code and machine-readable certificates used in the
reproducibility statements are supplied with the manuscript in the
supplementary directory \texttt{verification/}.  The entry points are
\begin{quote}\small\ttfamily
verify\_liu\_delta\_all\_n.py\par
verify\_zeta\_all\_n.py\par
verify\_zeta\_termwise\_audit.py\par
verify\_liu\_zeta\_root\_and\_transfer.py\par
verify\_delta\_zeta\_normal\_forms.py
\end{quote}
The additional program \texttt{verify\_liu\_6\_2\_obstructions.py}
tests limitations of restricted ansatz spaces; it is not a dependency of
either proof.  No external data set is used.

\paragraph{From height one to arbitrary height.} The two height-one proofs together establish
Theorem~\ref{thm:liu-all-r8}. The uniform argument in
Section~\ref{sec:uniformIV} uses a different grouping of the same
two-dimensional carry terms. The programs
\texttt{verify\_uniform\_height.py} and
\texttt{verify\_rhombus\_lift.py} check the reductions of moments,
the cubic identity for the analytic lift and its individual digit sectors.
The programs \texttt{verify\_cone\_sign.py} and
\texttt{verify\_sharp.py} check the boundary identities and the
finite tables in Section~\ref{sec:uniformIV}. A separate supplement
gives a second derivation of the constant row by reflection and
Bernoulli polynomials. That note and the calculation supplement are
released together with this article. In \texttt{GPU/parity/}, 112 pairs of adjacent
heights are evaluated directly by factorial sums and checked against
the integer recurrence. These numerical tests are independent of
the all-height proof.

\paragraph{An independent exact test.} The script
\texttt{independent/check\_liu\_heights.py}, written for the revision
of December 2026, computes both sequences exactly through the index
$420000$ from their recurrences. For $p=5,7,11,13,17,19$ it confirms
both congruences of Theorem~\ref{thm:liu-all-r8} modulo $p^4$ for
$n\le1200,600,301,236,177,158$, respectively. At every height
reachable below that index it confirms the first-digit law of
Theorem~\ref{thm:uniformIV} in $8569$ instances, the comparison of
heights of that theorem and of Corollary~\ref{cor:allparityIV} in
$10908$ pairs for each sequence, the sharper modulus
$p^{r+4v_p(m)}$ of Theorem~\ref{thm:limitIVA} in the same pairs,
and the valuation law of Theorem~\ref{thm:sharpfive} in $6319$ pairs
at $p=5$, including the classes $\alpha_2\equiv16$ and
$\alpha_3,\alpha_4\equiv21\pmod{25}$ and the valuations
$v_5(\alpha_s-\alpha_{s'})=s-1$ for $s<s'\le4$. The script
\texttt{independent/check\_external\_inputs.py} tests two inputs taken
from \cite{BlancoZeta}. The matrix of Table~1 there satisfies
$V(x+1)=R(x)V(x)$ for $0\le x<130$, and the congruences
$V(a+pt)\equiv A_\zeta(t)V(a)\pmod p$ and \eqref{eq:projective-V} with
$b\le2$ hold for $p=5,7,11$ at all indices up to $130$. The script also
compares the twelve residues printed in Table~2 there, at the $43$
heights of that table, with the first digits given by
Theorem~\ref{thm:uniformIV}. No discrepancy occurs. These tests do
not replace the proofs, and they do not verify the cited preprints.

\section*{Provenance}
OpenAI's ChatGPT assisted with mathematical derivations, revision of the
exposition and preparation of verification code. Claude assisted with
an independent verification pass in December 2026 and with the
independent exact test described above. The finite checks
documented in the supplement test particular identities and samples.
The proofs of the uniform statements are given in the text. No
independent human audit of all derivations or machine formalization
is claimed.


\begin{thebibliography}{99}
\raggedright
\bibitem{BlancoSeven} R. Blanco G\'omez, \emph{Integral Frobenius structures and supercongruences for seven sporadic Ap\'ery-like sequences}, preprint, 2026. \href{https://doi.org/10.5281/zenodo.24071393}{doi:10.5281/zenodo.24071393}.

\bibitem{BlancoSporadic} R. Blanco G\'omez, \emph{$p$-adic analyticity of sporadic Ap\'ery-like sequences along the towers $mp^r$}, preprint, 2026. \href{https://doi.org/10.5281/zenodo.23935071}{doi:10.5281/zenodo.23935071}.

\bibitem{BlancoZeta} R. Blanco G\'omez, \emph{A Frobenius structure in two summation variables and integral $p$-adic interpolation of the Almkvist--Zudilin numbers $(\zeta)$}, preprint, 2026. \href{https://doi.org/10.5281/zenodo.24089765}{doi:10.5281/zenodo.24089765}.

\bibitem{MalikStraub2016}
A. Malik and A. Straub, \emph{Divisibility properties of sporadic
Ap\'ery-like numbers}, Res. Number Theory \textbf{2} (2016), article 5.
\href{https://doi.org/10.1007/s40993-016-0036-8}{doi:10.1007/s40993-016-0036-8}.

\bibitem{AmdeberhanTauraso2016}
T. Amdeberhan and R. Tauraso, \emph{Supercongruences for the
Almkvist--Zudilin numbers}, Acta Arith. \textbf{173} (2016), 255--268.
\href{https://doi.org/10.4064/aa8215-2-2016}{doi:10.4064/aa8215-2-2016}.

\bibitem{AlmkvistZudilin2006}
G.~Almkvist and W.~Zudilin,
\emph{Differential equations, mirror maps and zeta values},
in \emph{Mirror Symmetry V}, AMS/IP Stud. Adv. Math. \textbf{38},
Amer. Math. Soc., Providence, RI, 2006, 481--515.

\bibitem{Cooper2012}
S.~Cooper,
\emph{Sporadic sequences, modular forms and new series for $1/\pi$},
Ramanujan J. \textbf{29} (2012), 163--183.
\href{https://doi.org/10.1007/s11139-011-9357-3}{doi:10.1007/s11139-011-9357-3}.

\bibitem{Gorodetsky2023}
O.~Gorodetsky,
\emph{New representations for all sporadic Ap\'ery-like sequences, with
applications to congruences},
Exp. Math. \textbf{32} (2023), no.~4, 641--656.
\href{https://doi.org/10.1080/10586458.2021.1982080}{doi:10.1080/10586458.2021.1982080}.

\bibitem{HelouTerjanian2008}
C.~Helou and G.~Terjanian,
\emph{On Wolstenholme's theorem and its converse},
J. Number Theory \textbf{128} (2008), 475--499.
\href{https://doi.org/10.1016/j.jnt.2007.06.008}{doi:10.1016/j.jnt.2007.06.008}.

\bibitem{Lehmer1938}
E.~Lehmer,
\emph{On congruences involving Bernoulli numbers and the quotients of
Fermat and Wilson},
Ann. of Math. \textbf{39} (1938), 350--360.
\href{https://doi.org/10.2307/1968791}{doi:10.2307/1968791}.

\bibitem{Liu2024}
J.-C. Liu,
\emph{Supercongruences involving Ap\'ery-like numbers and Bernoulli numbers},
\href{https://arxiv.org/abs/2403.19503v2}{arXiv:2403.19503v2} (2024).

\bibitem{LiuMao2026}
Y. Liu and G.-S. Mao,
\emph{Proof of some conjectural congruences involving Almkvist--Zudilin numbers $b_n$},
Frontiers of Mathematics \textbf{21} (2026), no.~4, 839--868.
\href{https://doi.org/10.1007/s11464-024-0231-1}{doi:10.1007/s11464-024-0231-1}.

\bibitem{MattareiTauraso2013}
S.~Mattarei and R.~Tauraso,
\emph{Congruences for central binomial sums and finite polylogarithms},
J. Number Theory \textbf{133} (2013), 131--157; \href{https://arxiv.org/abs/1012.1308v6}{arXiv:1012.1308v6}.
\href{https://doi.org/10.1016/j.jnt.2012.05.036}{doi:10.1016/j.jnt.2012.05.036}.  Equation numbering cited here refers to
arXiv version~6.

\bibitem{OsburnStraubZudilin2018}
R.~Osburn, A.~Straub and W.~Zudilin,
\emph{A modular supercongruence for ${}_6F_5$: an Ap\'ery-like story},
Ann. Inst. Fourier (Grenoble) \textbf{68} (2018), no.~5, 1987--2004.
\href{https://doi.org/10.5802/aif.3201}{doi:10.5802/aif.3201}.

\bibitem{Sun2020}
Z.-H. Sun,
\emph{Congruences for two types of Ap\'ery-like sequences},
\href{https://arxiv.org/abs/2005.02081v2}{arXiv:2005.02081v2} (2020).

\bibitem{Zagier2009}
D.~Zagier,
\emph{Integral solutions of Ap\'ery-like recurrence equations},
in \emph{Groups and Symmetries}, CRM Proc. Lecture Notes \textbf{47},
Amer. Math. Soc., Providence, RI, 2009, 349--366.

\bibitem{AlinquantOsburn}
B. Alinquant and R. Osburn, \emph{On sporadic sequences}, Monatsh. Math.
\textbf{205} (2024), 217--234. \href{https://doi.org/10.1007/s00605-024-01994-8}{doi:10.1007/s00605-024-01994-8}.

\bibitem{Gorodetsky2019}
O. Gorodetsky, \emph{$q$-congruences, with applications to supercongruences
and the cyclic sieving phenomenon}, Int. J. Number Theory
\textbf{15} (2019), 1919--1968. \href{https://doi.org/10.1142/S1793042119501069}{doi:10.1142/S1793042119501069}.
\end{thebibliography}
\end{document}